\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.06in]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{navy}{RGB}{21,62,99}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={Rational curves and Manin components on Fano complete intersections},
pdfauthor={},pdfsubject={Algebraic geometry},
pdfkeywords={Fano varieties, rational curves, geometric Manin conjecture, evaluation maps}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}

\newcommand{\OO}{\mathcal O}
\newcommand{\cL}{\mathcal L}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\Aone}{A_1}
\newcommand{\fr}{\mathrm{fr}}

\DeclareMathOperator{\Mor}{Mor}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Nef}{Nef}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\Sing}{Sing}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Rational curves and Manin components on\\ Fano complete intersections}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-3.1em}

\begin{abstract}
Let $X$ be a smooth complex Fano complete intersection of index $I$. We study morphisms from $\PP^1$ to $X$ taking a fixed point to a general point of $X$. For $I\geq3$ this space is smooth and irreducible in every positive degree, including for weighted complete intersections in the free locus of the ambient space. In index two we degenerate each dominant family to a tree of free lines. In index one we break off a line or a free conic from each dominant family of degree at least three. For general complete intersections in ordinary projective space, of dimension at least three in index two and at least four in index one, we determine all dominant components in every degree. There is exactly one Manin component of degree $e$ with respect to the hyperplane class if $Ie\geq3$, and none otherwise. For every smooth index-two complete intersection of dimension four or five we prove uniqueness in degrees at least the number of lines through a general point.
\end{abstract}
\begin{center}
\end{center}

\section{Introduction}\label{sec:intro}
Let $X$ be a smooth complex Fano variety and fix a point $o\in\PP^1$. Consider the evaluation map
$$
\ev\colon\Mor(\PP^1,X)\longrightarrow X,\qquad f\longmapsto f(o).
$$
We call an irreducible component of positive degree \emph{dominant} if it dominates $X$ under $\ev$. Equivalently, its general member is free. A dominant component can have reducible general evaluation fiber. For instance, a smooth cubic threefold contains six lines through a general point. In each degree the evaluation fiber of the family of covers of lines has six components, one for each line.

Let $A_1(X)$ be the group of one-cycles modulo algebraic equivalence. Geometric Manin's conjecture predicts a unique Manin component in each sufficiently positive algebraic class \cite{LT19,LRT,LT26}. We use the formulation for sections of $X\times\PP^1\to\PP^1$ in \cite[Definitions~4.10 and~4.11]{LRT}. We will show that for an interior nef curve class a component is Manin if and only if it is dominant and its general evaluation fiber is irreducible (Theorem~\ref{thm:manin}).

The irreducibility of spaces of rational curves on general hypersurfaces in $\PP^N$ of degree $d\leq N-2$ was studied by Harris, Roth and Starr \cite{HRS04} and Riedl and Yang \cite{RY19}. For complete intersections of low degree see Beheshti and Mohan Kumar \cite{BK13}. Tseng \cite{Tse19} obtained the two components of the space of stable maps to a general hypersurface of degree $N-1$ in a range of curve degrees. For smooth cubic hypersurfaces see Coskun and Starr \cite{CS09}, and for arbitrary smooth hypersurfaces of sufficiently large dimension relative to the degree see Browning and Vishe \cite{BV17} and Browning and Sawin \cite{BS23}.

Let $X\subset\PP^N$ be a smooth complete intersection of multidegree $(d_1,\ldots,d_c)$. Put $n=N-c$, $H=\OO_X(1)$ and $I=N+1-\sum_i d_i$, so that $-K_X=IH$. We write $e$ for the $H$-degree. We determine the dominant components in every degree. For $I\geq3$ the argument applies to every smooth member.

\Needspace{17\baselineskip}
\begin{theorem}\label{thm:classification}
Let $I\geq1$. Assume that $X$ is general of its multidegree if $I=1$ or $2$. In the ranges below, degree induces an isomorphism $A_1(X)\simeq\ZZ$. The dominant components of $\Mor_e(\PP^1,X)$ are as follows.
\begin{enumerate}
\item If $I\geq3$ and $n\geq3$, there is a unique dominant component $P_e$ for every $e\geq1$.
\item If $I=2$ and $n\geq3$, the lines form a single dominant component. For $e\geq2$ there are precisely two dominant components, $P_e$ and the component of $e$-fold covers of lines.
\item If $I=1$ and $n\geq4$, there is no dominant component in degree one. The free conics form a single dominant family. For odd $e\geq3$ there is a unique dominant component $P_e$. For even $e\geq4$ there are precisely two dominant components, $P_e$ and the component of $(e/2)$-fold covers of conics.
\end{enumerate}
In each case the $P_e$ are precisely the Manin components. A general member of $P_e$ is birational onto its image. The general evaluation fiber of $P_e$ is smooth and irreducible of dimension $Ie$.
\end{theorem}

The results of Lehmann and Tanimoto \cite{LT19,LT21}, Beheshti, Lehmann, Riedl and Tanimoto \cite{BLRT22} and Burke and Jovinelly \cite{BJ22} treat Fano threefolds. Okamura \cite{Oka24} studies del Pezzo manifolds, and Jovinelly and Okamura \cite[Theorems~1.1 and~1.2]{JO24} treat smooth Fano varieties of coindex three. In particular, for an index-two complete-intersection fourfold their Theorem~1.2 gives the unique component with general member an embedded free curve in each degree $e\geq2$. A special complete intersection may also have components consisting entirely of nonfree maps.

For $I\geq2$ and $n\geq3$ the assertion on $A_1(X)$ is classical. Tian and Zong \cite[Theorem~1.7]{TZ14} show that lines generate $\CH_1(X)$, and Debarre and Manivel \cite[Th\'eor\`eme~2.1]{DM98} prove that the scheme of lines is connected. In index one we obtain a generator of $A_1(X)$ by taking the difference of a free cubic and a free conic.

\begin{corollary}\label{cor:vf}
For a general complete intersection in the ranges of Theorem~\ref{thm:classification}, the locus of very free maps of degree $e$ is nonempty and irreducible precisely when
$$
e\geq\left\lceil\frac{n+1}{I}\right\rceil.
$$
For $I=2$ the family of free embedded conics has the Lefschetz property. For $I=1$ the family of free rational normal cubics has this property.
\end{corollary}

The existence assertion for very free curves is due to Coskun and Riedl \cite[Theorem~5.6]{CR}. The last two assertions give the families suggested by Koll\'ar \cite[Remark~10]{Kol15} for general complete intersections in these dimensions.

We now allow arbitrary weights. Let $\PP^{\fr}\subset\PP(w_0,\ldots,w_m)$ denote the open subset on which the scalar action on the punctured affine cone has trivial stabilizers. For a smooth complete intersection $X\subset\PP^{\fr}$ of weighted degrees $D_1,\ldots,D_c$, set
$$
H=\OO_X(1),\qquad I=\sum_{j=0}^m w_j-\sum_{i=1}^c D_i,\qquad n=m-c.
$$
By adjunction $-K_X=IH$. We call $I$ the index with respect to $H$. The hypotheses include smooth well-formed weighted complete intersections by \cite[Proposition~2.11 and Corollary~2.14]{PS20}. We call a rational curve of $H$-degree one a line and a rational curve of $H$-degree two a conic.

\begin{theorem}\label{thm:high}
Let $X\subset\PP^{\fr}$ be a smooth weighted complete intersection of positive dimension and index $I\geq3$. For every $e\geq1$ and general $x\in X$ the scheme
$$
\Mor_e(\PP^1,X\,;\,o\mapsto x)
$$
is nonempty, smooth and irreducible of dimension $Ie$. In particular, there is exactly one dominant component of degree $e$, and $A_1(X)\simeq\ZZ$ is generated by a line.
\end{theorem}

For $I\geq4$ the scheme in Theorem~\ref{thm:high} also has trivial \'etale fundamental group (Corollary~\ref{cor:purity}). Theorem~\ref{thm:homogeneous} gives the corresponding irreducibility statement in each multidegree for complete intersections in rational homogeneous varieties.

\begin{theorem}\label{thm:weighted}
Let $X\subset\PP^{\fr}$ be a smooth weighted complete intersection of positive dimension. Let $M$ be a dominant component of degree $e$.
\begin{enumerate}
\item If $I=2$, the number of lines through a general point is
$$
\nu=\frac{\prod_{i=1}^c D_i!}{\prod_{j=0}^m w_j!}.
$$
All these lines are free. If $e\geq2$, the stable-map closure of $M$ contains a free curve of degree $e-1$ with a free line attached. It also contains a tree of $e$ free lines through a general point.
\item If $I=1$ and $e\geq3$, the closure contains a free curve of degree $e-1$ with a line attached, or a free curve of degree $e-2$ with a free conic attached.
\end{enumerate}
\end{theorem}

Here and below the closure in the space of stable maps is taken after forgetting the parametrization. The degenerations in Theorem~\ref{thm:weighted} hold for each irreducible component of the general evaluation fiber. This distinction matters for special members, where the lines themselves may belong to several covering families.

\begin{theorem}\label{thm:special}
Let $X\subset\PP^N$ be any smooth complete intersection of dimension $n\geq4$ and index one or two. Degree induces an isomorphism $A_1(X)\simeq\ZZ$. There exists a Manin component in every sufficiently large degree. If $I=2$, there is at least one in every degree $e\geq \prod_i d_i!$, with uniqueness throughout this range when $n=4$ or $5$.
\end{theorem}

For a smooth well-formed weighted complete intersection of index two and dimension at least three, Proposition~\ref{extra:bounds} gives existence in all degrees $e\geq\nu$. Uniqueness in any one degree $q>\nu$ implies uniqueness in every degree $e\geq q$.

\subsection{Outline of the proof}
In Section~\ref{sec:eval} we associate to each dominant component a finite cover of $X$. Its sheets over a general point $x$ correspond to the components of the evaluation fiber. Gluing at $x$ and smoothing defines an addition on these components. The monodromy action preserves this addition. A fixed element of interior numerical class gives a Manin component.

In Section~\ref{sec:cone} we use binary forms representing maps through $x$. Their coefficients satisfy $\sum_i eD_i$ equations in $\sum_j ew_j$ variables. If the tuple has a common factor of weighted degree $k$ with $u$ distinct roots, its stratum has codimension at least $Ik-u$. In index at least three the boundary has codimension at least two, and connectedness gives irreducibility. In the two remaining cases the divisorial part of the boundary gives the degenerations above.

Section~\ref{sec:pairs} treats pairs of rational normal curves of degree at most four. We use this calculation in Section~\ref{sec:general} to compare smoothings. In index one a line is never free. We move its point of attachment over the divisor swept out by lines. Smoothing the same tree in two ways then identifies a sum of two cubics with a sum of three conics.

For a special index-two complete intersection we allow several covering families of lines. In Section~\ref{extra:section} we show that a sum of lines is fixed by monodromy if and only if the sum obtained by omitting repetitions is fixed. We then compare smoothings along the intersections of components of the scheme of lines.

\subsection{Statement on the use of artificial intelligence}

The exposition and mathematical arguments in this manuscript were generated and revised using artificial intelligence, with human intervention in the choice of questions and results.

The submitter is currently occupied with other research projects and intends to return to this manuscript for further revision. Given the extent of the material, this may take a considerable amount of time. The submitter believes that the results and constructions may be of interest to the mathematical community and therefore wishes to make the manuscript available in its present form.

\section{Components of the evaluation fiber}\label{sec:eval}

\subsection{Free maps}
Let $X$ be a smooth complex projective variety of dimension $n$, and
fix an ample line bundle $H$ on $X$. A map $f:\PP^1\to X$ is \emph{free}
if $f^*T_X$ is globally generated, and \emph{very free} if $f^*T_X$
is ample. Equivalently,
$$
H^1(\PP^1,f^*T_X(-o))=0,\qquad
H^1(\PP^1,f^*T_X(-2o))=0,
$$
respectively. We write $\ol M_{0,k}(X,e)$ for the space of genus-zero
stable maps of $H$-degree $e$ with $k$ marked points, and
$\ol M_{0,1}(X,e)_x$ for the fiber of evaluation over $x$. We use the
stack for deformation theory and the coarse space for irreducible
components.

For a dominant component $M\subset\Mor(\PP^1,X)$, let $M^{\fr}$
denote its free locus and put $M_x=\ev^{-1}(x)\cap M^{\fr}$. By
deformation theory \cite[II.3.5]{Kol96}, \cite[Theorem~5]{AK03},
$M^{\fr}$ is smooth of dimension $n-K_X\cdot f$ at $f$.
The tangent space is $H^0(\PP^1,f^*T_X)$. Both the evaluation at $o$
and the universal evaluation
$$
u:\PP^1\times M^{\fr}\longrightarrow X,\qquad (t,f)\longmapsto f(t)
$$
are smooth. In particular, $M_x$ is smooth of pure dimension
$-K_X\cdot f$ whenever it is nonempty.

\begin{lemma}\label{lem:free}
The following statements hold.
\begin{enumerate}
\item For every $d$ there is a proper closed subset $Z_d\subset X$
containing the image of every nonfree map of degree at most $d$.
\item Let $M$ be dominant, $\Theta\subset X$ a closed subset of
codimension at least two, and $D\subset X$ a reduced divisor. A
general map in $M$ avoids $\Theta$ and meets $D$ transversely in its
smooth locus. For general $x$ this holds for a general member of
every component of $M_x$.
\end{enumerate}
\end{lemma}

\begin{proof}
The locus of nonfree maps of bounded degree is closed in a scheme of
finite type. Let $B$ be a reduced irreducible component of this locus.
If $\PP^1\times B\to X$ were dominant, its differential would be
surjective at a general $(t,f)$ by generic smoothness. The image of
this differential is contained in the image of
$H^0(\PP^1,f^*T_X)\to T_{f(t)}X$, since any tangent vector at $t$
extends to a vector field on $\PP^1$. Generation at one point rules
out every negative summand of $f^*T_X$. This proves (1) by taking
the union of the closures of the images.

By smoothness of $u$, the preimage of $\Theta\cup\Sing(D)$ has
codimension at least two, hence does not dominate $M^{\fr}$. Apply
generic smoothness to the projection of $u^{-1}(D_{\rm sm})$ to
$M^{\fr}$. This proves the assertion over a dense open of $M^{\fr}$.
For general $x$ its complement has dimension less than $\dim M-n$
in $M_x$, which proves (2).
\end{proof}

\subsection{Evaluation and finite covers}
From now on let $X$ be Fano. Let $N_1(X)_{\ZZ}$ be the lattice of integral curve classes modulo numerical equivalence. We write $\Nef_1(X)$ for the cone of
numerical curve classes dual to the pseudoeffective divisor cone.
A class in its interior has positive intersection with every nonzero
effective divisor. For a smooth projective variety $Y$ and a big and
nef line bundle $L$, put
$$
a(Y,L)=\inf\{t\in\mathbb R\mid K_Y+tL\text{ is pseudoeffective}\}.
$$

Let $M$ be a dominant component. Denote by $Y_M\to X$ the
normalization of $X$ in the relative algebraic closure of $\CC(X)$ in
$\CC(M)$ for evaluation at $o$. Over a dense open $V\subset X$ there
is a factorization
\begin{equation}\label{eq:eval-factor}
\ev^{-1}(V)\cap M^{\fr}\longrightarrow T_M\longrightarrow V,
\qquad T_M=Y_M\times_X V,
\end{equation}
where the second morphism is finite \'etale and the first is smooth
and surjective with geometrically integral fibers. Indeed, normality of
$M^{\fr}$ gives the factorization. The generic fiber over $Y_M$ is
geometrically integral by construction and characteristic zero, so we
can shrink $V$ to obtain the assertion. The points of $T_{M,x}$ thus
parametrize the irreducible components of $M_x$ for $x\in V$.

The following construction of an $a$-cover is due to Lehmann and
Tanimoto \cite[Proposition~5.15]{LT19}, see also
\cite[Proposition~3.9]{BJ22}. We include the argument to record the
Galois property of the cover.

\begin{lemma}\label{lem:evalcover}
Suppose that the class $\beta$ of $M$ lies in the interior of
$\Nef_1(X)$ and that $M_x$ has $r>1$ components for general $x$.
Then $Y_M\to X$ has degree $r$ and is not Galois. A general member
of $M$ lifts to $Y_M$. For a resolution $Y\to Y_M$ which is an
isomorphism over the smooth locus, the composite $h:Y\to X$ satisfies
$a(Y,-h^*K_X)=1$. There is a dominant component of $\Mor(\PP^1,Y)$
mapping dominantly to $M$.
\end{lemma}

\begin{proof}
The degree follows from \eqref{eq:eval-factor}. The universal
evaluation $u$ gives the same relative algebraic closure, since over
an open of the source we can choose automorphisms taking $o$ to $t$
algebraically in $t$, and adjoining a transcendental variable
preserves the relative algebraic closure. Thus $u$ factors through
$Y_M$ by normality. The image of $\Sing(Y_M)$ in $X$ has codimension
at least two. By Lemma~\ref{lem:free} a general member of $M$
therefore lifts to $Y$, and these lifts sweep out $Y$.

Let $N$ be a component containing the general lift. Its image under
composition with $h$ has closure $M$ by maximality of $M$. A lift
of a general map is determined by its value at one point over the
finite \'etale locus, so $\dim N=\dim M$. The general members
$\tilde f$ of $N$ and $f=h\circ\tilde f$ of $M$ are free. Comparing
dimensions gives
$$
R\cdot\tilde f=0,\qquad R=K_Y-h^*K_X.
$$
The ramification divisor $R$ is effective, so a general lift is
disjoint from it. For $t<1$, the class $K_Y-th^*K_X$ has negative
intersection with the movable class of $\tilde f$. This proves
$a(Y,-h^*K_X)=1$.

A smooth complex Fano variety is rationally connected
\cite{Cam92,KMM92}, hence simply connected
\cite[Corollary~4.18]{Deb01}. By purity of the branch locus
\cite[Exp.~X, Th\'eor\`eme~3.1]{SGA1}, the finite map $Y_M\to X$
has a branch divisor. If the extension were Galois, all points over
a general point of any branch component would be ramified by
transitivity on the primes above it. A general $f$ meets that
component since $\beta$ is interior, and avoids its exceptional
closed subsets of codimension at least two in $X$ by
Lemma~\ref{lem:free}. Its lift would meet $R$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:no-lift}
Suppose that $\beta$ is interior and that $M_x$ is irreducible for
general $x$. Put $W=X$ or $X\times\PP^1$. In the first case write
$C_f=f$, and in the second case write $C_f=(f,\mathrm{id})$.
For every fixed finite cover $Z\to W$ of degree $r>1$ with $Z$
normal and integral, a general $C_f$ has no lift to $Z$.
\end{proposition}

\begin{proof}
Let $v:\PP^1\times M^{\fr}\to W$ be evaluation of $C_f$. It is
smooth and its general fiber is irreducible. For the graphs this
fiber is isomorphic to $M_x$, and for $W=X$ the assertion follows
by locally reparametrizing the source. In particular
$\CC(W)$ is algebraically closed in $\CC(\PP^1\times M)$.

Suppose a general $C_f$ lifts. Choose a resolution $Y\to Z$ as in
Lemma~\ref{lem:evalcover} and let $h:Y\to W$ be the composite.
The image of $\Sing(Z)$ in $W$ has codimension at least two, hence
is avoided by a general $C_f$ by smoothness of $v$. The lifts to
$Z$ are parametrized by a scheme of finite type since the pullback
of an ample line bundle on $W$ is ample on $Z$ and its degree on
the lifts is fixed. Thus there is a component $N$ of maps to $Y$,
or of sections over $\PP^1$ in the graph case, dominating $M$.
The lifts cover $Y$ since their images cover a dense subset of $W$
and $\dim Y=\dim W$.

The degree of $N\to M$ is at most $r$ by uniqueness of a lift with
prescribed value over the finite \'etale locus. On the other hand
$$
\CC(\PP^1\times M)\otimes_{\CC(W)}\CC(Z)
$$
is a field of degree $r$ over $\CC(\PP^1\times M)$ and embeds in
$\CC(\PP^1\times N)$ by the universal lift. Hence a general $C_f$
has exactly $r$ distinct lifts in $N$.

A general lift $\tilde C$ is free by dominance. In the graph case,
maps whose composition with $Y\to\PP^1$ has degree one form the
product of the section space with $\Aut(\PP^1)$ by reparametrization.
Thus, writing $\epsilon=0$ for $W=X$ and $\epsilon=3$ for the graph
case, we have
$$
\dim Y-K_Y\cdot\tilde C-\epsilon
=\dim N=\dim M=\dim W-K_W\cdot C_f-\epsilon.
$$
All $r$ lifts of a general $C_f$ therefore avoid the ramification
divisor of $h$. At their points $Y\to Z$ is locally an open immersion
by Zariski's main theorem, since it is birational and quasi-finite
there and $Z$ is normal. The lifts give disjoint sections of the
pullback of $Z\to W$ lying in its \'etale locus.

The finite map is flat outside a closed subset of codimension at
least two in $W$, which a general $C_f$ avoids. Its pullback is
therefore finite flat of degree $r$. Each of the $r$ sections is
open and closed, so they exhaust the pullback. In particular $C_f$
misses the branch locus, since a geometric fiber at a branch point
in the flat locus is nonreduced.

As in Lemma~\ref{lem:evalcover}, there is a branch divisor on the
simply connected variety $W$. For $W=X$ this contradicts the
interiority of $\beta$. A prime divisor on the product has line
bundle $L\boxtimes\OO(k)$ with $k\geq 0$ and $L$ effective. Either
$L$ is nontrivial or $k>0$, so $L\cdot\beta+k>0$. This gives the
same contradiction for the graphs.
\end{proof}

\subsection{Manin components}
We recall the definition for the product fibration
$\cX=X\times\PP^1\to\PP^1$ from
\cite[Definitions~4.5, 4.7, 4.10 and~4.11]{LRT}.
A morphism $h:Y\to X'$ from a smooth projective variety to a smooth
Fano variety over a field of characteristic zero is \emph{thin} if
it is generically finite onto its image and has no rational section
over $X'$. Put $a=a(Y,-h^*K_{X'})$ and
$\kappa=\kappa(K_Y-h^*K_{X'})$. A thin morphism is
\emph{exceptional} in the following cases.
\begin{enumerate}
\item It is nondominant and $a\geq 1$.
\item It is dominant, $a=1$, and either $\kappa>0$ or $\kappa=0$
and the map is geometrically non-Galois.
\item It is dominant, $a=1$, $\kappa=0$, and the map is geometrically
Galois and face contracting in the sense of
\cite[Definition~4.26]{LST22}.
\end{enumerate}
A component of sections is \emph{exceptional} if there is a morphism
$\cY\to\cX$ over $\PP^1$ from a smooth projective variety, exceptional
on the generic fiber, and a component of sections sweeping out
$\cY$ which maps dominantly to the given component. The other
components are called \emph{Manin components}.

\begin{theorem}\label{thm:manin}
Let $X$ be a smooth complex Fano variety and $M$ an irreducible
component of $\Mor(\PP^1,X)$ of class $\beta$ in the interior of
$\Nef_1(X)$. Then $M$ is Manin if and only if it is dominant and
its general evaluation fiber is irreducible. For dominant $M$
this is equivalent to the assertion that for each fixed finite
cover of $X$ of degree greater than one with normal integral source,
a general member of $M$ has no lift.
\end{theorem}

\begin{proof}
Suppose first that $M$ is nondominant. Resolve the closure of the
union of its images and let $j:Y\to X$ be the resulting morphism.
A general member lifts uniquely by properness on the smooth source
curve. The lift of the generic member spreads out over an open of
$M$. A component $N$ containing these lifts sweeps out $Y$ and
dominates $M$. Comparing the dimension at a general free lift
$\tilde f$ with the lower bound from deformation theory gives
$$
\dim Y-K_Y\cdot\tilde f=\dim N\geq\dim M
\geq \dim X-K_X\cdot f .
$$
Hence $(K_Y-j^*K_X)\cdot\tilde f<0$ on a movable class and
$a(Y,-j^*K_X)>1$. The map $j\times\mathrm{id}$ makes $M$ exceptional.

If $M$ is dominant with reducible general evaluation fiber, use
$h\times\mathrm{id}$ for $h$ in Lemma~\ref{lem:evalcover}. The
effective ramification divisor has nonnegative Iitaka dimension,
and the cover remains non-Galois after extension of the algebraically
closed ground field. Thus $M$ is exceptional in this case as well.

Finally, if $M$ is dominant with irreducible general evaluation
fiber, its graphs sweep out a dense subset of $\cX$. Any morphism
as in the definition accounting for $M$ must be dominant and
generically finite of degree greater than one. Passing to its finite
Stein factor contradicts Proposition~\ref{prop:no-lift} for the graphs.
The last equivalence follows from Lemma~\ref{lem:evalcover} and
Proposition~\ref{prop:no-lift} for $W=X$.
\end{proof}

\subsection{Smoothing pointed trees}

A pointed genus-zero stable map $(C,p,F)$ over $x=F(p)$ is \emph{unobstructed over $x$} if
$$
H^1(C,E_F(-p))=0,\qquad E_F=F^*T_X.
$$
A free tree is a stable map whose restriction to every noncontracted component is free.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:tree}
An unobstructed pointed tree over $x$ lies on a unique component of $\ol M_{0,1}(X,e)_x$. Its general deformation over $x$ has smooth source and is free. One may smooth any prescribed subset of the nodes, keeping the others. The following criteria hold.
\begin{enumerate}
\item Every pointed free tree is unobstructed over $x$ and $E_F$ is globally generated.
\item Suppose $C=C'\cup_y L$ with $p\in C'$, where $C'$ is a free tree and $L\simeq\PP^1$. If $H^1(L,E_F|_L)=0$ and the images at $y$ of
$$
H^0(C',E_F|_{C'}(-p))\quad\text{and}\quad H^0(L,E_F|_L)
$$
span $T_{F(y)}X$, then $C$ is unobstructed over $x$.
\item If $p$ lies on a contracted component with smooth branches attached directly to it and no further components, unobstructedness over $x$ is equivalent to freeness of all the branches.
\end{enumerate}
\end{lemma}

\begin{proof}
Add auxiliary markings to stabilize the source. The obstruction to deforming the map over a deformation of this source with value at $p$ fixed lies in $H^1(C,E_F(-p))$ \cite[Theorems~15 and~42]{AK03}. The source deformations are smooth with independent smoothing parameters at the nodes \cite{Knu83,FP97}. Thus the stack is smooth over the source deformations at the given point. Its coarse space is locally irreducible there. Semicontinuity gives freeness after smoothing.

For (1), remove a leaf $B$ away from $p$ with attaching point $q$. The kernel of restriction to the remaining tree is $E_F|_B(-q)$, which has vanishing first cohomology. Induction gives the vanishing. Sections extend from a component by matching values successively. For (2) use the normalization sequence at $y$. In (3) the restriction to the contracted component after twisting is $\OO(-1)^n$, so the obstruction group is the direct sum of $H^1(B,E_F|_B(-q))$ over the branches.
\end{proof}

Fix a degree bound and shrink the base of evaluation simultaneously for the finitely many dominant components in these degrees. For general $x$ call an irreducible component of the pointed free locus a \emph{label} at $x$. Denote their set by $\cL_x$, adjoining $0$ for the constant map. We may equivalently take a geometric generic point when considering all degrees. The positive labels are the points of the finite evaluation covers over $x$. Monodromy orbits correspond to dominant components, and fixed labels to components with irreducible general evaluation fiber. Since $\Aut(\PP^1,o)$ is connected, passing to one-pointed stable maps preserves these labels.

An unobstructed tree lies in the closure of a unique label by Lemma~\ref{lem:tree}. Its smoothing label is locally constant in families of unobstructed trees over $x$. Given two positive labels $a,b$, attach representatives at $o$ to distinct points of a contracted $\PP^1$ carrying the mark over $x$. Call the resulting tree a bouquet and denote its smoothing label by $a+b$.

\begin{proposition}\label{prop:sum}
This operation makes $\cL_x$ a commutative monoid with identity $0$. It is equivariant for monodromy and additive in $A_1(X)$. A bouquet of curves of labels $a_1,\ldots,a_k$ has label $\sum_i a_i$.
\end{proposition}
\begin{proof}
Varying the representatives and the attaching points gives an irreducible family of free trees. For $k\geq3$ degenerate the central component to two contracted components with the first two branches on one and the mark and remaining branches on the other. Smooth the two edges to the first two branches with the intervening node fixed. This replaces them by a branch of label $a_1+a_2$. The assertion for three branches gives associativity and the general case follows by induction. The construction works in families over the evaluation base, and specialization of image cycles preserves algebraic equivalence.
\end{proof}

\begin{lemma}\label{lem:slide}
Let $f$ have label $a$ at $x$. Attach a free map from a dominant component $N$ to $f$ at $t\ne o$, keeping the mark $o$ on $f$. The resulting label is $a+b$ for some label $b$ of $N$ at $x$.
\end{lemma}
\begin{proof}
The incidence $\PP^1\times_{f,X,\ev} N^{\fr}$ is smooth over $\PP^1$. Its component through the given pair meets $f^{-1}(U)$, for the common evaluation open $U$. There it is the inverse image of a connected component of the pulled-back finite \'etale cover for $N$, since the map to that cover is smooth and surjective with irreducible fibers. Each such component projects onto $f^{-1}(U)$, so the pair deforms to one over $o$. At the collision of the mark with the attaching point the stable limit inserts the contracted component of a bouquet. All these trees are free.
\end{proof}

\begin{proposition}\label{prop:absorb}
Suppose $\rho(X)=1$ and let $p$ be a positive invariant label. For any dominant component $N$, the sum $p+b$ is independent of the label $b$ of $N$ over $x$ and is invariant.
\end{proposition}
\begin{proof}
By Koll\'ar's Lefschetz theorem \cite[Corollary~8]{Kol15}, for a general map $f$ in the component corresponding to $p$ the map
$$
\pi_1(f^{-1}(U))\longrightarrow\pi_1(U)
$$
is surjective. This holds for general $f$ in the label at general $x$. The pulled-back cover for $N$ is therefore connected. In the proof of Lemma~\ref{lem:slide} all the bouquets with second label in this orbit belong to a connected family. Monodromy preserves the common sum.
\end{proof}

\begin{lemma}\label{lem:cycles}
If $X$ is smooth projective and rationally connected, the classes of free rational curves generate $A_1(X)$ as a group.
\end{lemma}
\begin{proof}
By \cite[Theorem~1.3]{TZ14} it suffices to treat a rational curve. Attach very free teeth to its normalization and smooth the comb by \cite[Proposition~2.4]{TZ14} with $d=-1$. The smoothing is free. Subtracting the classes of the teeth gives the assertion.
\end{proof}

\begin{corollary}\label{cor:orbit}
Let $X$ be a smooth complex Fano variety. The following statements hold.
\begin{enumerate}
\item Let $M$ be a dominant component of class $\beta\in A_1(X)$ with numerical class in the interior of $\Nef_1(X)$. If $M_x$ has $s$ irreducible components for general $x$, there is a Manin component of class $s\beta$.
\item Every rational ray in the interior of $\Nef_1(X)$ contains the numerical class of a Manin component with very free general member.
\item If $\rho(X)=1$, such a component exists in every sufficiently large degree measured in the primitive unit of the numerical curve lattice. If moreover the kernel of $A_1(X)\to N_1(X)_{\ZZ}$ is finite, this holds in every algebraic class of sufficiently large degree.
\end{enumerate}
\end{corollary}
\begin{proof}
The sum of the $s$ labels is invariant and has class $s\beta$. Apply Theorem~\ref{thm:manin}. If the general member of $M$ is very free, a general representative of each label is very free. A bouquet with at least one very free branch and the remaining branches free has very free general smoothing. Indeed, twist the tangent pullback by the negatives of two smooth points on the very free branch. Its first cohomology vanishes by removing the other branches successively, as in Lemma~\ref{lem:tree}. This proves (2) by the existence of a very free curve on the given ray \cite[Theorem~1.5]{JLR26}.

Suppose $\rho(X)=1$. Starting with an invariant label as in (2), we can add arbitrary free labels by Proposition~\ref{prop:absorb}, preserving both invariance and very freeness of the general smoothing. By Lemma~\ref{lem:cycles} the free degrees generate the numerical lattice as a group. Their nonnegative sums therefore contain all sufficiently large integers.

For the last assertion fix a free class $\alpha$ of positive degree. The quotient $A_1(X)/\ZZ\alpha$ is finite and generated by free classes. Choose a nonnegative sum of free classes representing each residue. After subtracting the class of the initial invariant label, every sufficiently positive class is one of these sums plus a nonnegative multiple of $\alpha$. This gives the result.
\end{proof}

\section{The cone of maps through a point}\label{sec:cone}

Let $X\subset\PP^{\fr}\subset\PP(w_0,\ldots,w_m)$ be as in the introduction,
with equations $F_i$ of weighted degrees $D_i$. We assume $I\geq 1$
and take degrees with respect to $H=\OO_X(1)$. The punctured cone
$\widehat X\to X$ is a $\mathbb G_m$-torsor, and the coordinate
$x_j$ is a section of $H^{\otimes w_j}$.

\subsection{Common zeros of the coordinate sections}
Fix $o=[1:0]\in\PP^1$ and a lift $\hat x\in\widehat X$ of $x\in X$.
For $e\geq 0$, let
$$
V_e=\left\{(U_j)_{j=0}^m\ \middle|\;
 U_j\in H^0(\PP^1,\OO(ew_j)),\quad U_j(1,0)=\hat x_j\right\}.
$$
Write $W_e\subset V_e$ for the closed subscheme cut out by the coefficients
of the binary forms $F_i(U)$ and $W_e^\circ$ for the open subscheme of tuples
without a common zero. In particular $W_0=W_0^\circ=\{\hat x\}$.
For a binary form $h$ of degree $k$ with $h(1,0)=1$, put
$$
h\cdot V=(h^{w_j}V_j)_j,\qquad V\in V_{e-k}.
$$

\begin{lemma}\label{lem:coefficients}
There is a natural isomorphism
$$
W_e^\circ\simeq \Mor_e(\PP^1,X\,;\,o\mapsto x).
$$
Every geometric point of $W_e$ has a unique expression $h\cdot V$ with
$V\in W_{e-k}^\circ$ and $0\leq k=\deg h\leq e$.
\end{lemma}

\begin{proof}
An isomorphism $f^*H\simeq\OO(e)$ taking the frame at $o$ given by $\hat x$
to the standard frame is unique. It exists in families, since after twisting
by $\OO(-e)$ a line bundle of relative degree zero on $\PP^1_S$ is pulled
back from $S$ and the frame trivializes its restriction to $o\times S$.
The pullbacks of the coordinate sections give $U$. Conversely a tuple
without a common zero defines an equivariant map of the corresponding
punctured line bundles, hence a morphism to $X$ with the given frame.

An arbitrary tuple $U$ defines a morphism off its common zeros which
extends to $g:\PP^1\to X$ by properness. Put $b=\deg g$, and let
$V\in W_b^\circ$ represent $g$. Comparing the two frames off the common
zeros gives a rational section $h$ of $\OO(e-b)$ with $h(o)=1$ and
$U_j=h^{w_j}V_j$. At every point some $V_j$ is a unit in a local
trivialization, so $h$ has no pole. Thus $b\leq e$. Uniqueness follows
from the uniqueness of $g$ and the free scalar action.
\end{proof}

\begin{proposition}\label{prop:cone}
For general $x$, the scheme $W_e$ is a complete intersection of pure
dimension $Ie$, connected in codimension one. The open subscheme
$W_e^\circ$ is smooth. The locus where $h$ has degree $k$ and $u$ distinct
zeros has dimension at most
\begin{equation}\label{eq:cone-bound}
I(e-k)+u.
\end{equation}
In particular, if $I\geq 2$, then $W_e^\circ$ is nonempty and dense in $W_e$.
\end{proposition}

\begin{proof}
Choose $x$ as in Lemma~\ref{lem:free} for degrees at most $e$.
Every nonconstant map in $W_b^\circ$, $b\leq e$, is free. Hence
$W_b^\circ$ is smooth of pure dimension $Ib$ when nonempty, including
$b=0$. For fixed multiplicities the zeros of $h$ vary in $u$ parameters,
which gives \eqref{eq:cone-bound} by Lemma~\ref{lem:coefficients}.

The coefficient of $s^{eD_i}$ in $F_i(U(s,t))$ is $F_i(\hat x)=0$.
The remaining coefficients give $e\sum_i D_i$ equations in the affine
space $V_e$ of dimension $e\sum_j w_j$. Thus each component has dimension
at least $Ie$, and \eqref{eq:cone-bound} gives the reverse inequality
since $u\leq k$. This proves the complete intersection assertion. For
$I\geq 2$ the inequality is strict for every $k>0$.

The substitution $t\mapsto\lambda t$ gives positive weights on the
nonconstant coefficients in $V_e$ and contracts every component of
$W_e$ to $(s^{ew_j}\hat x_j)_j$. For a partition of the components into
two nonempty sets let $A,B$ be their respective unions. They meet at
the vertex. At the generic point of any component of $A\cap B$, the
punctured local spectrum is disconnected. The local ring is
Cohen--Macaulay, so its dimension is at most one by
\cite[Proposition~2.1]{Har62}. Hence $\dim(A\cap B)=Ie-1$.
\end{proof}

\subsection{Specialization to a pointed tree}
The multiplicities in Lemma~\ref{lem:coefficients} record the individual
degrees of the branches appearing in a stable limit.

\begin{lemma}\label{lem:graph-limit}
Let a family over a smooth pointed curve specialize from $W_e^\circ$ to
$h\cdot V$. Write $g$ for the morphism represented by $V$. After a finite
base change the stable limit of the graphs in $\PP^1\times X$ has a
component mapping isomorphically to $\PP^1$, carrying $o$ and mapping
to $X$ by $g$. At each zero $p$ of $h$ there is a tree attached to this
component of total $H$-degree $\operatorname{ord}_p h$, and these are all
the attached trees.
\end{lemma}

\begin{proof}
Take the limit in the proper space of pointed stable maps to
$\PP^1\times X$ \cite[Theorem~1]{FP97}. The degree over the first
factor is one. Away from the zeros of $h$, the original tuples define
a morphism on the whole family, so the component of degree one over
$\PP^1$ maps to $X$ by $g$. Choose a sufficiently divisible $l$ and a
general form $G$ of weight $l$ avoiding the images in $X$ of all nodes
and contracted components, and vanishing identically on no positive
component. On the family of graphs its zero divisor is finite flat over
the base. The pushforward of its special fiber to $\PP^1$ is
$$
\operatorname{div}G(h\cdot V)=g^*(G=0)+l\operatorname{div}(h),
$$
by specialization of the binary forms. The first term is the contribution
of the component mapping isomorphically to $\PP^1$. Each remaining tree
contributes $l$ times its $H$-degree at the point of attachment. A tree
of degree zero attached at a single point with at most one mark is
unstable. This proves the assertion, since $h(o)=1$.
\end{proof}

For a component $\Gamma$ of $W_e^\circ$ with $e>0$ we write $\ol\Gamma$ for the
closure of its image in $\ol M_{0,1}(X,e)_x$. In applying
Lemma~\ref{lem:graph-limit} we forget the projection to $\PP^1$ and
stabilize. Denote by $D_1$ the closure of the union of the lines on $X$.
For $I=1$ it is a proper closed subset. Indeed a free map of positive
degree has anticanonical degree at least two by its differential, and
Lemma~\ref{lem:free} applies to the nonfree lines.

\begin{theorem}\label{thm:break}
Fix $e\geq 1$ and take $x$ general. The following statements hold.
\begin{enumerate}
\item If $I\geq 3$, then $W_e$ is normal and integral, and $W_e^\circ$
is irreducible.
\item If $I=2$ and $e\geq 2$, then for each component $\Gamma$ of
$W_e^\circ$ there is a component $G$ of $W_{e-1}^\circ$ such that for
general $g\in G$ and general $t\in\PP^1$ there is a free line $L$
through $g(t)$ with $g\cup_t L\in\ol\Gamma$. In particular every label
of degree $e$ is a sum of $e$ labels of lines.
\item If $I=1$ and $e\geq 3$, then for each component $\Gamma$ of
$W_e^\circ$ one of the following holds.
\begin{enumerate}
\item There is a component $G$ of $W_{e-1}^\circ$ such that for general
$g\in G$ there are a point $t$ with $g(t)\in D_1$ and a line $L$
through $g(t)$ with $g\cup_t L\in\ol\Gamma$.
\item There is a component $G$ of $W_{e-2}^\circ$ such that for general
$g\in G$ and general $t$ there is a free map $q$ of degree two,
birational onto its image, with $g\cup_t q\in\ol\Gamma$. In this case
the label of $\Gamma$ is the sum of the label of $G$ and a label of
degree two.
\end{enumerate}
\end{enumerate}
In each tree the mark is $o$ on the component of $g$ and $t\ne o$.
\end{theorem}

\begin{proof}
Write $\Gamma^c$ for the closure in $W_e$ and
$\partial\Gamma=\Gamma^c\setminus\Gamma$. Every point of
$\partial\Gamma$ is a specialization along a curve with general point
in $\Gamma$, so Lemma~\ref{lem:graph-limit} applies. Since $W_e^\circ$
is smooth, $\Gamma^c$ meets all the other components of $W_e$ only in the
boundary.

If $I\geq 3$, the boundary has codimension at least $I-1\geq 2$ by
\eqref{eq:cone-bound}. The complete intersection $W_e$ is regular in
codimension one, hence normal by Serre's criterion. It is connected by
Proposition~\ref{prop:cone}, hence integral.

Suppose $I=2$. The only boundary stratum that can have dimension
$2e-1$ is the one with $k=u=1$. It is the union of the images
of $(\PP^1\setminus\{o\})\times G$, as $G$ varies over the components of
$W_{e-1}^\circ$, by multiplication by the normalized linear form with
zero $t$. Each image has dimension $2e-1$ by uniqueness of the
factorization. If $W_e$ is reducible, Proposition~\ref{prop:cone}
shows that $\Gamma^c$ contains one such image, since it meets the
union of the other components in dimension $2e-1$. If $W_e$ is
irreducible it contains all these images. The space $W_{e-1}^\circ$
is nonempty by the same proposition.

For general $(t,g)$ in this product, $g(t)$ avoids the closure of the locus
swept out by nonfree lines, since $g(o)=x$ avoids it. The tree over
$t$ has degree one, so is a single free line by stability. The assertion
about sums now follows by Lemma~\ref{lem:slide} and induction on $e$.

Suppose $I=1$. The tuples $h\cdot\hat x$ with $\deg h=e$ form a locus
of dimension $e$ in the boundary. Its closure is a component of $W_e$
different from $\Gamma^c$. By Proposition~\ref{prop:cone},
$\partial\Gamma$ contains an irreducible closed subset of dimension
$e-1$. Consider the general point $h\cdot V$ of such a subset and let
$s_1$ be the number of simple zeros of $h$ among its $u$ distinct zeros.

Each simple zero $p$ carries a line, so $g(p)\in D_1$. If $k=e$,
then $g$ is constant with value $x\notin D_1$. In that case all the
zeros are multiple and the dimension is at most $e/2<e-1$.
If $k<e$, the possible simple zeros belong to the finite set $g^{-1}(D_1)$.
Thus \eqref{eq:cone-bound} improves on $\partial\Gamma$ to
$$
e-1\leq e-k+u-s_1,\qquad k-u+s_1\leq 1.
$$
A simple zero contributes one to $k-u+s_1$ and a multiple zero of
order $a$ contributes $a-1$. Hence there is a single zero $t$, of
order one or two.

In the first case equality of dimensions implies that $g$ varies
densely in a component of $W_{e-1}^\circ$. The attached tree is a
line. In the second case $(t,g)$ varies densely in the product of
$\PP^1$ with a component of $W_{e-2}^\circ$. Thus $g(t)$ avoids
$D_1$ and the closed set swept out by nonfree maps of degree two.
A degree-two tree with two positive components would contain a line
through $g(t)$. The only possibility is a single free map of degree
two, which cannot cover a line. Lemma~\ref{lem:slide} gives the
assertion on labels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
For $I\geq 3$, Proposition~\ref{prop:cone} and Theorem~\ref{thm:break}
give one label in each positive degree, with smooth pointed space of
dimension $Ie$. Thus there is one dominant component and its general
evaluation fiber is irreducible. If $c_e\in\Aone(X)$ is the class of
a free curve of degree $e$, then $c_{e+e'}=c_e+c_{e'}$ by
Proposition~\ref{prop:sum}. Lemma~\ref{lem:cycles} gives
$\Aone(X)=\ZZ c_1$, and $H\cdot c_1=1$.
\end{proof}

\begin{corollary}\label{cor:purity}
If $I\geq 4$, then for every $e\geq 1$ and general $x$ the scheme
$\Mor_e(\PP^1,X\,;\,o\mapsto x)$ has trivial \'etale fundamental group.
\end{corollary}

\begin{proof}
The complement of $W_e^\circ$ in $W_e$ has codimension at least three.
All the local rings of $W_e$ there are complete intersections of
dimension at least three. By \cite[Exp.~X, Proposition~3.3 and
Th\'eor\`eme~3.4(ii)]{SGA2}, every finite \'etale cover of $W_e^\circ$
extends uniquely to $W_e$.

Let $K=\CC(W_e)$. Applying $t\mapsto\lambda t$ to the generic tuple
defines a morphism $\mathbb A^1_K\to W_e$ taking $0$ to the vertex
and $1$ to the generic point. The pullback of the extended cover to
$\mathbb A^1_K$ is constant, since over $\ol K$ the affine line has
no connected finite \'etale cover of degree greater than one by
Riemann--Hurwitz. Its fiber at $0$ is split since the vertex is defined over $\CC$, hence so is its fiber
at $1$. Normality of $W_e$ gives the assertion.
\end{proof}

\subsection{The number of lines in index two}

\begin{proposition}\label{prop:linecount}
Suppose $I=2$. Through a general point of $X$ there are exactly
$$
\nu=\frac{\prod_{i=1}^c D_i!}{\prod_{j=0}^m w_j!}
$$
lines, all of which are free.
\end{proposition}

\begin{proof}
The scheme $W_1^\circ$ is smooth of dimension two and all its maps
are free. The group $\Aut(\PP^1,o)$ acts by substitutions
$(s,t)\mapsto (s+\mu t,\lambda t)$, where $\lambda\ne 0$.
Choose $j_0$ with $\hat x_{j_0}\ne 0$. Translation adds
$w_{j_0}\hat x_{j_0}\mu$ to the coefficient of $s^{w_{j_0}-1}t$ in
$U_{j_0}$. Setting this coefficient equal to zero gives a slice
$\Sigma$ for translations, meeting $W_1\setminus W_1^\circ$ only
at the vertex, since a boundary tuple is $(s+\mu t)\cdot\hat x$.

The remaining action of $\mathbb G_m$ has weights $1,\ldots,w_j$
for each $j$, with one copy of $1$ omitted. It is free on
$W_1^\circ\cap\Sigma$ since each degree-one map is birational onto
its image. The quotient there is a smooth zero-dimensional scheme.
Its points are the lines through $x$. Indeed, the normalization
of each such line is unramified and injective over general $x$.
To see this last assertion, the space of unpointed free maps of
degree one has dimension $\dim X-1$, and the finitely many points
on each source mapping to singular points of its image therefore
sweep out a proper subset of $X$.

Thus in the weighted projectivization of $\Sigma$ the lines are
cut out by forms of weights $1,\ldots,D_i$ for each $i$. The ambient
dimension is $\sum_j w_j-2=\sum_i D_i$. For weights $a_0,\ldots,a_r$
with at least one $a_j=1$, the morphism
$$
\PP^r\longrightarrow\PP(a_0,\ldots,a_r),\qquad
[z_j]\longmapsto[z_j^{a_j}]
$$
is finite of degree $\prod_j a_j$. It is flat over the free quotient
locus by miracle flatness. Pulling back our equations and applying
B\'ezout gives $\prod_i D_i!$ points counted with multiplicities.
Dividing by the degree of this morphism proves the formula.
\end{proof}

\begin{example}
An intersection of two quadrics in $\PP^5$ has four lines through
a general point. For a quartic double solid in $\PP(1,1,1,1,2)$
and a smooth sextic in $\PP(1,1,1,2,3)$ the numbers are respectively
$4!/2!=12$ and $6!/(2!\,3!)=60$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Every dominant component has a label at a general point. Apply
Theorem~\ref{thm:break} to this label. In index two, the expression
as a sum of lines gives a bouquet in its closure by
Proposition~\ref{prop:sum}, and Proposition~\ref{prop:linecount}
gives the number of choices of a line. In index one the two
specializations are precisely those of Theorem~\ref{thm:break}(3).
\end{proof}

\subsection{Complete intersections in homogeneous varieties}

Let $Y=G/P$ be a rational homogeneous variety, possibly a product.
Let $H_1,\ldots,H_r$ be the fundamental globally generated line
bundles dual to the Schubert line classes $\ell_1,\ldots,\ell_r$
\cite[\S 1]{Bri05}. For a map to a subvariety of $Y$ we use the
ambient multidegree $\beta=(\beta_i)_i$ given by the $H_i$.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:homogeneous}
Let $X\subset Y$ be a smooth connected complete intersection of
positive dimension of divisors in globally generated systems
$|L_1|,\ldots,|L_c|$. Put
$$
I_i=\left(-K_Y-\sum_{j=1}^c L_j\right)\cdot\ell_i.
$$
Suppose $I_i\geq 2$ for every $i$. For every nonzero
$\beta\in\ZZ_{\geq 0}^r$ and general $x\in X$, the scheme
$\Mor_\beta(\PP^1,X\,;\,o\mapsto x)$ is nonempty and smooth of
dimension $\sum_i I_i\beta_i$. Every label of multidegree $\beta$
is a sum of labels of Schubert line classes.

If all $I_i\geq 3$, this scheme is irreducible. There is a unique
dominant component of each nonzero multidegree, and multidegree
identifies $\Aone(X)$ with $\ZZ^r$ and $\Nef_1(X)$ with
$\mathbb R_{\geq 0}^r$.
\end{theorem}

\begin{proof}
The $H_i$ give a closed immersion $Y\hookrightarrow\prod_i\PP(V_i)$
for $V_i=H^0(Y,H_i)^\vee$. Each section of $L_j$ is the restriction
of a multihomogeneous polynomial $P_j$. Indeed, the multiplication
map from products of fundamental sections is equivariant for the
simply connected semisimple cover and nonzero. Its target is
irreducible by Borel--Weil \cite{Ser54}.

Choose representatives $\hat x_i$ of the images of $x$. Let $Q^\circ$
be the space of maps to $Y$ of multidegree $\beta$ with value $x$
at $o$, represented by tuples
$$
U_i\in H^0(\PP^1,\OO(\beta_i))\otimes V_i,\qquad U_i(o)=\hat x_i.
$$
This space is nonempty by smoothing a tree of translates of Schubert
lines. It is smooth of dimension $-K_Y\cdot\beta$ since $T_Y$ is
globally generated. The unpointed morphism space is irreducible by
\cite{Tho98} or \cite[Theorem~1]{KP01} and smoothness of the
genus-zero stable-map stack for homogeneous targets. Here one uses
three marked points to fix the parametrization of the smooth source.
The evaluation morphism is homogeneous with connected stabilizer $P$,
so its smooth fiber $Q^\circ$ is irreducible as well. Indeed, $P$
preserves each component of the fiber and the translates of distinct
components would disconnect the total space.

Let $Q$ be the reduced affine closure of $Q^\circ$ and $W\subset Q$
the zero scheme of the coefficients of $P_j(U)$. Both are cones for
$t\mapsto\lambda t$, with vertex $(s^{\beta_i}\hat x_i)_i$.
The equations number $q=\sum_j L_j\cdot\beta$, so every component
of $W$ has dimension at least
$$
M=\dim Q-q=\sum_i I_i\beta_i.
$$
Dividing each $U_i$ by its normalized common factor $h_i$ gives a
map $g$ to $X$, since away from the zeros it takes values in the
closed subvariety $Y$ and satisfies the equations $P_j=0$. At each
zero $p$ of the product of the $h_i$, let
$\lambda_p=(\operatorname{ord}_p h_i)_i$. The multidegree of $g$
is $\alpha=\beta-\sum_p\lambda_p$.

Choose $x$ general for these finitely many multidegrees, using the
ample polarization $\sum_i H_i$ on $X$. The map $g$ is free or
constant, so for fixed multiplicities the loss in dimension from
$M$ is at least
$$
M-\sum_i I_i\alpha_i-\#\{p\}
  =\sum_p\left(\sum_i I_i\lambda_{p,i}-1\right).
$$
Each summand is positive. Thus the smooth locus of tuples without common zeros
$W^\circ=W\cap Q^\circ$ is nonempty and dense in every component,
and $W$ has pure dimension $M$.

We claim that $W$ is connected in codimension one. The completion
of the local ring of $Q$ at the vertex is a domain. Indeed, the
weight filtration and the powers of the homogeneous maximal ideal
are cofinal since the grading is positive and finitely generated.
The lowest nonzero homogeneous terms of two series have nonzero
product since $Q$ is integral. Grothendieck's connectedness theorem
\cite[Exp.~XIII, Th\'eor\`eme~2.1]{SGA2} applied to the $q$ equations
in this complete local domain gives connectedness in dimension $M-1$
of the completed zero scheme. A partition of the components meeting
only in dimension at most $M-2$ would persist on completion, since
all components contain the vertex and completion is faithfully flat
and preserves the dimensions of the quotient local rings. This
proves the claim.

If all $I_i\geq 3$, the dimension loss at the boundary is at least
two. The claim and smoothness of $W^\circ$ give irreducibility.
The unique classes of free maps add under smoothing by
Proposition~\ref{prop:sum}, and generate $\Aone(X)$ by
Lemma~\ref{lem:cycles}. Their multidegrees give the asserted
isomorphism. Each axis has a covering family and each $H_i|_X$ is
effective, giving the assertion about the nef cone of curves.

Finally suppose only that $I_i\geq 2$ and that $\sum_i\beta_i>1$.
If $W$ is irreducible, write $\beta$ as a sum of two nonzero
multidegrees and smooth a bouquet of free representatives through
$x$. If $W$ is reducible, the closure of the given label meets
another component in dimension $M-1$. The dimension estimate forces
a single zero $p$ with $\lambda_p=\ell_i$ in the Schubert basis
and $I_i=2$. The residual map is nonconstant. For a general tuple
in this intersection $g(p)$ avoids the closed locus swept out by
nonfree maps of class $\ell_i$, since $g(o)=x$ avoids it and a
restriction to finitely many choices of $p$ would cost one more
dimension. Applying Lemma~\ref{lem:graph-limit} in each projective
factor shows that the attached tree has multidegree $\ell_i$.
It consists of one free line. Lemma~\ref{lem:slide} and induction
on $\sum_i\beta_i$ finish the proof.
\end{proof}

\section{Pairs of rational normal curves}\label{sec:pairs}

Let $B$ be the open subset of the space of tuples $F=(F_1,\ldots,F_c)$ of forms of degrees $d_i\geq 2$ on $\PP^N$ whose common zero locus $X_F$ is a smooth complete intersection of dimension $n=N-c$. Let $\mathcal X\to B$ be the universal complete intersection. Put $I=N+1-\sum_i d_i$. We denote by $A_e(X_F)$ the open locus of free morphisms $\PP^1\to X_F$ which are embeddings onto rational normal curves of degree $e$.

We will use the following observation for the morphisms to $B$ and to $\mathcal X$. If $A\to S$ is smooth and dominant, $S$ is integral and $A\times_S A$ is irreducible, then the geometric generic fiber of $A\to S$ is irreducible. Indeed, its irreducible components are disjoint. If there were more than one, the pairs in the same component and the pairs in distinct components would give two nonempty Galois invariant open and closed subsets of the geometric generic fiber of the square. Both descend to the generic point of $S$, a contradiction.

\subsection{Restrictions to a union of two curves}

Throughout the next two subsections let $e\in\{2,3,4\}$ and $N\geq e$. Fix $x\in\PP^N=\PP(V)$ and let $Q_e(x)$ be the space of embeddings $f\colon\PP^1\to\PP^N$ onto rational normal curves of degree $e$ with $f(o)=x$. By fixing a lift of $x$ at $o$, we identify $Q_e(x)$ with an open subset of an affine space of dimension $e(N+1)$. Let $(f_1,f_2)\in Q_e(x)^2$ have distinct images $C_1,C_2$. Put $Z=C_1\cap C_2$, $\ell=\operatorname{length}(Z)$, $\Sigma_j=\langle C_j\rangle$, $\Lambda=\Sigma_1\cap\Sigma_2$ and $r=\dim\Lambda$. For $d\geq 2$ define
$$
\delta_d=2ed+1-\rk\left(H^0(\PP^N,\OO(d))\longrightarrow
H^0(C_1,\OO(d))\oplus H^0(C_2,\OO(d))\right),\qquad q=\delta_2.
$$

\begin{lemma}\label{lem:pairtrace}
We have $\ell\leq 2e$, $\delta_d=\ell-1$ for $d\geq 3$ and $q\geq\ell-1$. Suppose $r<e$. Put $T_j=C_j\cap\Lambda$, $\tau_j=\operatorname{length}(T_j)$ and $u=\min(\tau_1,\tau_2)-1$. Then
$$
q\leq u\leq r,\qquad q=u\ \Longrightarrow\ q=\ell-1.
$$
\end{lemma}

\begin{proof}
The ideal sheaf of a rational normal curve in its span is $2$-regular by projective normality and the vanishing of $H^1(C_j,\OO_{C_j})$. The same holds in $\PP^N$. Thus a quadric through $C_1$ missing some point of $C_2$ exists and $\ell\leq 2e$. The ideal sheaf of the union is $4$-regular by \cite[Corollary~1.9]{Sid02}. For $d\geq 2$, sections of $\OO_{C_1}(d)$ interpolate on $Z$. Hence $h^0(C_1\cup C_2,\OO(d))=2(ed+1)-\ell$, and restriction onto this space is surjective for $d\geq 3$.

Write $R_j\subset\operatorname{Sym}^2 V$ for the annihilator of the quadrics containing $C_j$. Then $\dim R_j=2e+1$ and $\dim(R_1\cap R_2)=q+1$. Suppose $r<e$ and write $\Lambda=\PP(W)$. Each $T_j$ is contained in a hyperplane section of $C_j$ and is therefore linearly independent. In particular $\tau_j\leq r+1$. We claim that
$$
R_j\cap\operatorname{Sym}^2 W=\langle\nu_2(T_j)\rangle_{\rm vec},
$$
where the right side denotes the vector span under the quadratic Veronese embedding. Indeed, the linear equations of $\Lambda$ restrict on $C_j\simeq\PP^1$ to a system of degree $e$ with fixed divisor $T_j$. After removing this divisor the system is constant or contains a base point free pencil. Multiplying by all binary forms of degree $e$ gives the full space of sections of $\OO_{\PP^1}(2e)$ vanishing on $T_j$, by the pencil sequence and $H^1(\PP^1,\OO(\tau_j))=0$. These products are the restrictions of the quadrics vanishing on $\Lambda$. Dualizing proves the claim.

Since $R_1\cap R_2\subset\operatorname{Sym}^2 W$, the claim gives $q+1\leq\min(\tau_1,\tau_2)$. If equality holds and $\tau_1\leq\tau_2$, every quadric on $\Lambda$ vanishing on $T_2$ vanishes on $T_1$. The ideal sheaf of $T_2$ is $2$-regular by linear independence, so $T_1\subset T_2$. Thus $T_1=Z$.
\end{proof}

\begin{lemma}\label{lem:paircost}
In $Q_e(x)^2$ the condition $\ell\geq 1+v$ has codimension at least $(N-2)v$ for $0\leq v\leq e$. For fixed $r<e$ the locus with $\dim\Lambda=r$ and $\tau_1,\tau_2\geq 1+u$ has codimension at least
$$
r(N-2e+r)+2(e-r-1)u.
$$
\end{lemma}

\begin{proof}
Choose a subscheme of $Z$ of length $1+v$ containing $x$. Its two inverse images on $\PP^1$ and their identification preserving $o$ depend on at most $2v$ parameters. Indeed, for $a$ distinct support points the positions use $2(a-1)$ parameters, and the changes of local parameters use $1+v-a$. Fix $f_1$ and these data. Binary forms of degree $e$ interpolate on the second inverse image. Matching the two tuples of forms there imposes $(N+1)v$ conditions, up to multiplication by a unit with value one at $o$, which uses $v$ parameters.

The two spans correspond to vector $e$-planes in $V/\widehat{x}$, where $\widehat{x}$ is the line representing $x$. The condition that their intersection have dimension $r$ has codimension $r(N-2e+r)$. For fixed spans the $e-r$ equations of $\Lambda$ in $\Sigma_j$ pull back to independent binary forms vanishing at $o$. A further common divisor of degree $u$ imposes $(e-r)u$ conditions and varies in dimension $u$. The two choices are independent.
\end{proof}

\subsection{Coincident spans}

\begin{lemma}\label{lem:pairspan}
Suppose $\Sigma_1=\Sigma_2=\PP^e$, and let $\eta$ be the dimension of the vector space of quadrics in this span containing both curves. Then
$$
q=4e+1-\binom{e+2}{2}+\eta.
$$
For $e=2$ we have $\eta=0$. For $e=3$ we have $\eta\leq 1$, and $\eta=1$ imposes at least three conditions among pairs with coincident spans. For $e=4$ we have $\eta\leq 3$, and $\eta\geq 2$ and $\eta=3$ impose at least one and nine conditions, respectively.
\end{lemma}

\begin{proof}
The formula follows by restriction to the common span. Fix $C_1$. The rational normal curves through $x$ in $\PP^e$ vary in dimension $e(e+1)-2$, by dividing out the automorphisms of $(\PP^1,o)$. Two distinct plane conics have no common quadratic equation.

For $e=3$, two independent quadrics through $C_1$ intersect in degree four, so they cannot both contain $C_2$. The quadrics through $C_1$ form a net. On a smooth quadric the twisted cubics have type $(1,2)$ or $(2,1)$. On a quadric cone their strict transforms on $\mathbb F_2$ have class $E+3f$, where $E$ is the negative section and $f$ is a fiber. Indeed the hyperplane class is $E+2f$ and the strict transform meets $E$ nonnegatively. Each of these systems has dimension five. This gives at most $2+5$ parameters instead of ten.

Let $e=4$. Take $C_1=[s^4:s^3t:s^2t^2:st^3:t^4]$ with $x$ the first coordinate point. On a general diagonal translate of $C_1$ the binomial quadrics $X_iX_j-X_kX_l$ with $i+j=k+l$ give nonzero multiples of the five monomials $s^{8-a}t^a$ for $2\leq a\leq 6$. Thus at least five of the six independent quadrics through $C_1$ have independent restrictions for a general $C_2$.

Suppose $\eta\geq 3$. Two independent common quadrics cut out a surface of degree four, since each quadric is irreducible. If the surface is integral, a third independent quadric cuts out $C_1\cup C_2$ scheme-theoretically. Indeed, the complete intersection has degree eight, is generically reduced by the degree count and has no embedded components. Its quadrics are the three chosen ones up to linear combination. The net determines the residual curve $C_2$, so the choices have dimension at most $\dim\operatorname{Gr}(3,6)=9$.

Otherwise each curve lies on a nondegenerate component, necessarily of degree at least three. Thus both curves lie on the same cubic surface, and all common quadrics contain it since $2\cdot 3<8$. By the classification of varieties of minimal degree \cite{EH87}, this surface is a smooth cubic scroll or a cone over a twisted cubic. In either case its ideal has three independent quadrics, given by the minors of its scroll matrix.

The smooth scrolls vary in dimension $24-6=18$ by the action of $\operatorname{PGL}_5$ on the embeddings of $\mathbb F_1$ by $E+2f$. The cones vary in dimension $4+12=16$ by choosing the vertex and the twisted cubic in the quotient. The degree and nonnegative intersection with $E$ give the classes $E+3f$ or $2E+2f$ on $\mathbb F_1$, and $E+4f$ on the resolution $\mathbb F_3$ of the cone. These systems have dimension at most six, as follows from
$$
h^0(\mathbb F_b,\OO(aE+mf))=\sum_{j=0}^a h^0(\PP^1,\OO(m-jb)).
$$
Rational normal quartics in $\PP^4$ form a single orbit of dimension $24-3=21$. Hence there are at most $18+6-21=3$ parameters for the surface through $C_1$ and at most six more for $C_2$. This gives the asserted codimension $18-9=9$.
\end{proof}

\subsection{The incidence over the universal complete intersection}

\begin{lemma}\label{lem:pairdeficit}
Suppose that $e=2$, $I=2$, $n\geq 3$, or that $e\in\{3,4\}$, $I=1$, $n\geq 4$. On the locus $C_1\neq C_2$ put $\Delta=\sum_i\delta_{d_i}$. Each stratum of fixed positive $\Delta$ has codimension greater than $\Delta$ in $Q_e(x)^2$, with the possible exception of coplanar conics for two quadrics in $\PP^5$.
\end{lemma}

\begin{proof}
We may stratify further by the discrete invariants above. By Lemma~\ref{lem:pairtrace} we have $\Delta\leq cq$. If every $d_i\geq 3$, then $\Delta=c(\ell-1)$ and $N-2\geq 2c$. Since $\ell-1<2e$, the bound $(N-2)\min(\ell-1,e)$ of Lemma~\ref{lem:paircost} suffices. We may assume that some $d_i=2$.

Suppose $r<e$. If $q=u$, then $q=\ell-1\leq r$, and the codimension is at least $(N-2)q>cq$. If $0<q<u$, then $e\geq 3$, $r\geq 2$, $n\geq 4$ and $c\geq 2$. For $r=2$ we have $u=2$, $q=1$, and the second bound in Lemma~\ref{lem:paircost} is $2(N-4)>c$ for both $e=3,4$.

It remains to consider $e=4$, $r=3$. The traces $T_j$ are hyperplane sections of length four. The span condition gives $3(N-5)\geq 3(c-1)>c$, so only $q=2$ needs consideration. We claim that it imposes at least two more conditions. This holds if both traces are nonreduced, since their discriminants are independent. Otherwise fix $T_2$ and suppose $T_1$ reduced. Its three points besides $x$ vary in an open subset of $\Lambda^3$ by the action of the projective group fixing $x$. By the proof of Lemma~\ref{lem:pairtrace}, their Veronese images modulo $\langle\nu_2(T_2)\rangle_{\rm vec}$ span a space of dimension at most one. The projected Veronese spans a six-dimensional vector space. Once a nonzero image is chosen each of the other two points satisfies at least one condition, and if all images vanish the same bound holds. Thus the codimension is at least $3(c-1)+2>2c$.

Finally let $r=e$, of codimension $e(N-e)$ before imposing conditions on $\eta$. For $e=2$ we have $q=3$ and $2(N-2)>3c$ since $c\leq n-1$, except when $n=3$, $c=2$. For $e=3$ we have $q=3+\eta$, and $3(N-3)>3c$ and $3(N-3)+3>4c$. For $e=4$ we have $q=2+\eta$. Now $4(N-4)\geq 4c$ and $4(N-4)+9>5c$ since $c\leq n$. Lemma~\ref{lem:pairspan} gives the strict inequality in all cases.
\end{proof}

\begin{lemma}\label{lem:unpointed}
Let $I=1$ and $n\geq 4$. If $A_2(X_F)$ is nonempty for general $F\in B$, then it is irreducible for general $F$.
\end{lemma}

\begin{proof}
Let $A\to B$ be the space of pairs $(F,f)$ with $f\in A_2(X_F)$. It is smooth of relative dimension $n+2$ by freeness. Thus every component of $A\times_B A$ has dimension $\dim B+2(n+2)$. Pairs with the same image have dimension $\dim B+n+2+3$, since we only vary the parametrization of the second conic.

Consider pairs of distinct conics in $\PP^N$ without a prescribed common point. If the two planes are disjoint, the conics impose $2(2d+1)$ independent conditions on a form of degree $d\geq 2$. Otherwise write $r$ for the dimension of their intersection. The two planes satisfy $(r+1)(N-4+r)$ conditions. Forms on the two planes lift simultaneously to $\PP^N$ precisely when they agree on the intersection. On either plane we may modify a lift from the conic by a multiple of its quadratic equation.

For $r=0$ the loss is therefore zero unless both conics pass through the intersection point. This imposes two more conditions, giving $N-2>c$ against a loss of at most one per equation. For $r=1$ the loss is at most two per equation, since the quadratic equation of either conic restricts nontrivially to the common line. Here $2(N-3)>2c$. For $r=2$ the ideal of the union in the plane is generated by the product of the conic equations, so the loss is at most four per equation and $3(N-2)>4c$ since $c\leq n$.

It follows that the locus of disjoint planes is dense in the square. Indeed, before imposing the incidences with $X_F$, the parametrized conics vary in dimension $3(N+1)-1$, and
$$
2(3N+2)-2\sum_i(2d_i+1)=2(n+2).
$$
Over the open of pairs with disjoint planes the tuples vanishing on the two conics form a vector bundle. Smoothness of the complete intersection and freeness of the two maps are open conditions. Thus the square is irreducible and the observation at the beginning of the section applies.
\end{proof}

\begin{proposition}\label{prop:pairs}
Assume that $e=2$, $I=2$, $n\geq 3$, or that $e\in\{3,4\}$, $I=1$, $n\geq 4$. Suppose $A_e(X_F)$ is nonempty for general $F\in B$. Then for general $F$ and general $x\in X_F$ the fiber of $A_e(X_F)$ under evaluation at $o$ over $x$ is irreducible. In particular $A_e(X_F)$ is irreducible and its closure is a dominant component with geometrically integral generic evaluation fiber.
\end{proposition}

\begin{proof}
Let $\mathcal A\to\mathcal X$ be the space of triples $(F,x,f)$ with $f\in A_e(X_F)$ and $f(o)=x$. It is smooth of relative dimension $Ie$ by freeness. In particular each component of $\mathcal A\times_{\mathcal X}\mathcal A$ has dimension $\dim\mathcal X+2Ie$. The locus of pairs with the same image has dimension $\dim\mathcal X+Ie+2$, since the second parametrization fixes the mark. This is smaller since $Ie>2$.

For distinct images the tuples containing both curves form a vector space of codimension $\sum_i(2ed_i+1)-\Delta$ in the space of equations. We have
$$
\dim B+N+2e(N+1)-\sum_i(2ed_i+1)=\dim\mathcal X+2Ie.
$$
By Lemma~\ref{lem:pairdeficit} the locus with $\Delta>0$ has smaller dimension. In the exceptional case both quadrics would contain the plane of the two conics. A smooth intersection of two quadrics in $\PP^5$ contains no plane, since its Picard group is generated by the hyperplane class by the Lefschetz theorem and a plane would be a divisor of degree one.

The remaining open subset is dense in the square. It is an open of a vector bundle over the irreducible locus of pairs with distinct images and $\Delta=0$ as $x$ varies in $\PP^N$. Hence the square is irreducible. The observation at the beginning of the section and spreading out give the assertion about the fiber. Finally, evaluation on $A_e(X_F)$ is smooth, so every component dominates $X_F$. This proves the last assertion.
\end{proof}

\section{The classification for general complete intersections}\label{sec:general}
In this section $X\subset\PP^N$ is general of its multidegree and all linear equations have been removed. We use $A_e(X)$ as in Section~\ref{sec:pairs}. For $n\geq3$, the Lefschetz theorem gives $\Pic(X)=\ZZ H$ \cite[Exp.~XII, Corollaire~3.7]{SGA2}. In particular the class of every nonconstant free map is interior.

\begin{lemma}\label{lem:multiple}
Let $M$ be a dominant component whose general member is a multiple cover. Then the underlying birational map is free of anticanonical degree two.
\end{lemma}
\begin{proof}
Write a general member as $h\circ u$, with $h$ birational onto its image and $\deg u=j>1$. By the splitting of $h^*T_X$, freeness of $h\circ u$ implies freeness of $h$. Put $b=-K_X\cdot h$. Since $h$ is nonconstant, its differential gives $b\geq2$. There are $n+b$ parameters for $h$ and $2j+1$ for $u$. Changing the parametrization of the intermediate line gives a three-dimensional orbit in each fiber of composition. Thus
$$
n+jb=\dim M\leq n+b+2j-2,
$$
so $(j-1)(b-2)\leq0$.
\end{proof}

\begin{lemma}\label{lem:cover}
Let $C$ be a smooth free rational curve of anticanonical degree two through a general point $x$ and let $a$ be its label. For $j\geq1$ the label $ja$ consists of the degree-$j$ covers of $C$ taking $o$ to $x$. Every stable map in its closure has image in $C$.
\end{lemma}
\begin{proof}
One has $T_X|_C\simeq\OO(2)\oplus\OO^{n-1}$ by freeness and the tangent sequence. The covers with prescribed value are free and form a closed irreducible locus of dimension $2j$ in the pointed space, hence a component. The bouquet of $j$ copies of $C$ smooths over $x$ inside $C$ by Lemma~\ref{lem:tree}. Properness of the pointed stable-map space of $C$ gives the last assertion.
\end{proof}

\subsection{Index two}
Assume $I=2$ and $n\geq3$. Let $\Lambda$ be the set of lines through a general point $x$. By Proposition~\ref{prop:linecount}, $|\Lambda|=\prod_i d_i!\geq2$.

\begin{proposition}\label{prop:two}
The lines form a single dominant family. There is an invariant degree-two label $p_2$ such that
$$
a+b=p_2\qquad(a,b\in\Lambda,\ a\ne b).
$$
For all $e\geq2$, the labels of degree $e$ are the pairwise distinct labels $ea$ for $a\in\Lambda$ and a single invariant label $p_e$.
\end{proposition}
\begin{proof}
By \cite[Th\'eor\`eme~2.1]{DM98} the scheme of lines on the general $X$ is smooth and connected. Indeed its expected dimension is $n-1$ and $N-2-c=n-2>0$. The free lines are nonempty, so $\Lambda$ is one monodromy orbit.

Two distinct lines through $x$ smooth to a free conic, since their sum as a cycle is not twice a line. The same holds for the associated bouquet after stabilizing without the mark. Thus $A_2(X)$ is nonempty and Proposition~\ref{prop:pairs} gives the common label $p_2$. By Proposition~\ref{prop:absorb}, $p_{e+1}=p_e+a$ is independent of $a$ and invariant for $e\geq2$.

Every label is a sum of line labels by Theorem~\ref{thm:break}. If two of the summands are distinct the sum is $p_e$. The remaining sums $ea$ are distinguished from each other and from $p_e$ by Lemma~\ref{lem:cover}.
\end{proof}

\subsection{The divisor swept out by lines}
For the rest of this section $I=1$ and $n\geq4$, so $\sum_i d_i=N$ and $c\leq n$. Denote the reduced union of the lines on $X$ by $D_1$.

\begin{lemma}\label{lem:standard}
The locus $D_1$ is a divisor. There is a closed subset $\Theta\subset X$ of codimension at least two such that $D^\circ=D_1\setminus\Theta$ is smooth and the universal line over $D^\circ$ is finite \'etale. For every line $L$ meeting $D^\circ$ one has
$$
T_X|_L\simeq\OO(2)\oplus\OO^{n-2}\oplus\OO(-1).
$$
At $y\in L\cap D^\circ$ the image of $H^0(L,T_X|_L)\to T_yX$ equals $T_yD^\circ$.
\end{lemma}

\begin{proof}
Fix $L=\{z_2=\cdots=z_N=0\}$. The linear terms normal to $L$ of the equations containing it give an arbitrary matrix
$$
\OO_L^{N-1}\longrightarrow\bigoplus_i\OO_L(d_i-1)
$$
for the normal map twisted by $-1$. The target is globally generated with $N$ sections. General columns are linearly independent as sections and generate at every point, since rank failure at a fixed point has codimension $N-c>1$. Thus $N_{L/X}(-1)$ has rank $n-1$, degree $-n$ and no sections. Splitting gives $N_{L/X}=\OO^{n-2}\oplus\OO(-1)$, whence the asserted tangent splitting. Call such a line standard.

The incidence of lines with defining tuples is a vector bundle over the Grassmannian before restricting to smooth targets. The preceding construction and Bertini give standard lines on smooth members. Since $H^1(N_{L/X})=0$ there, the projection to the equation space is dominant. Its general fiber is smooth of dimension $2(N-1)-\sum_i(d_i+1)=n-2$. The nonstandard lines in this fiber form a closed subset of dimension at most $n-3$.

On a standard line, $H^0(N_{L/X}(-1))=0$ makes evaluation of the universal line unramified. Its image has dimension $n-1$ on each component. Remove the singular locus of this image, the image of the nonstandard lines and the locus of positive-dimensional fibers. The complement gives $D^\circ$. Properness and the differential criterion give the finite \'etale map. Its tangent image is the image of the sections of $T_X|_L$.
\end{proof}

\begin{lemma}\label{lem:transport}
Let $x\in X$ be general. Suppose a label $\lambda$ contains in its closure the degenerations $g\cup_t L$ of Theorem~\ref{thm:break}(3)(a), with $g$ general of label $b_1+b_2$ for two positive labels. Then $\lambda=b'_1+b_2$ or $\lambda=b_1+b'_2$, where $\deg b'_i=\deg b_i+1$.
\end{lemma}
\begin{proof}
Let $C'$ be a pointed free tree over $x$ with a smooth point $z$ on a positive-degree component meeting $D^\circ$ transversely there. Attaching a line at $z$ gives an unobstructed tree over $x$. Indeed, the sections on the line span the tangent hyperplane to $D^\circ$ by Lemma~\ref{lem:standard}. A vector field on the component of $z$ vanishing at the mark or at the node towards the mark gives the missing tangent direction. It extends by zero towards the mark and by matching values on the other branches. Apply Lemma~\ref{lem:tree}(2).

In the pointed stable-map component of $b_1+b_2$, take the open of free trees avoiding $\Theta$ whose pullback of $D_1$ is reduced and supported away from the nodes and the mark. Freeness on all components is open here, since smoothing any connected subtree of a free tree preserves freeness by the one-mark vanishing. This open is irreducible and contains both a general $g$ and a bouquet of general representatives of $b_1,b_2$, by Lemma~\ref{lem:free}.

Choosing a point of the pullback divisor and a line over it defines a finite \'etale cover of this open on the stable-map stack. Indeed the divisor is proper with simple zeros in the relative smooth locus, and the second choice is finite \'etale by Lemma~\ref{lem:standard}. The component containing $(g,t,L)$ surjects onto the open. The attached trees have constant smoothing label $\lambda$ by the first paragraph. Over the bouquet the point lies on one branch, say the first. Smooth just the node to the line, keeping the central component. The two new branches are free by Lemma~\ref{lem:tree}(3) and semicontinuity. The second branch still has label $b_2$. This gives $\lambda=b'_1+b_2$ as claimed.
\end{proof}

\subsection{Conics, cubics and quartics}

\begin{proposition}\label{prop:conics}
The free conics on $X$ form a nonempty irreducible family. Those through a general $x$ form a finite set $\Lambda$ of cardinality at least two.
\end{proposition}

\begin{proof}
There are no free lines, so every free degree-two map embeds onto a conic. Fix a smooth conic $C$ with equation $Q$ in the plane $z_3=\cdots=z_N=0$. Write the defining forms through $C$ as $QA_i+\sum_{j\geq3}z_jG_{ij}$. On $C\simeq\PP^1$ the normal map is
$$
\OO(4)\oplus\OO(2)^{N-2}\longrightarrow\bigoplus_i\OO(2d_i)
$$
with entries $A_i|_C$ and $G_{ij}|_C$. All these entries are arbitrary by projective normality.

After twisting by $\OO_{\PP^1}(-1)$ both spaces of sections have dimension $2N$. Choose $A_1|_C=t^{2d_1-4}$ and $A_i=0$ for $i>1$. Multiplication by the four monomials of degree three gives the terms of $t$-exponents $2d_1-4,\ldots,2d_1-1$ in the first row. The remaining monomials in each row occur in pairs of exponents $2k,2k+1$. Assign one column to each pair, with entry $s^{2d_i-2-2k}t^{2k}$ in that row and zero elsewhere. This realizes an isomorphism on sections.

Consequently the normal map for general equations through $C$ is surjective with trivial kernel bundle $N_{C/X}$. The target is smooth along $C$ and smooth elsewhere by Bertini \cite[III.10.9]{Har77}. Since $H^1(N_{C/X})=0$, the conic deforms with the target. Apply Lemma~\ref{lem:unpointed} to obtain irreducibility.

A free conic through $x$ is isolated modulo parametrization by Lemma~\ref{lem:cover}. If it were unique, the universal conic would be birational to $X$ by evaluation. The induced rational map to the space of conics would have the general conic as a fiber. Pull back a moving pencil from a projective model of that space and remove the fixed part. Its divisor class is $mH$ for some $m>0$. By Lemma~\ref{lem:free} a general conic avoids the base locus, and the pencil is constant on it. This contradicts $mH\cdot C=2m$. Thus $\Lambda$ has at least two elements, and it is a single monodromy orbit.
\end{proof}

\begin{proposition}\label{prop:34}
At a general point $x$ the unique degree-three label $p_3$ has general member a rational normal cubic. The degree-four labels are $2a$ for $a\in\Lambda$ and one label $p_4$ with general member a rational normal quartic. Both $p_3$ and $p_4$ are invariant.
\end{proposition}
\begin{proof}
By the splitting argument in Lemma~\ref{lem:multiple}, the only free multiple covers in these degrees are double covers of free conics. They give the labels $2a$ by Lemma~\ref{lem:cover}.

A general free conic meets $D_1$ since $D_1$ is ample. By Lemma~\ref{lem:free} the intersection is transverse in $D^\circ$. Attaching a line there and smoothing gives a free cubic by the argument of Lemma~\ref{lem:transport}. Two distinct conics through $x$ smooth to a free quartic which is birational onto its image. Indeed a limit cycle of double covers is twice an effective cycle.

We show that the general birational map of degree $e=3,4$ in any dominant component spans $\PP^e$. In the ambient morphism space the locus of maps with span $\PP^a$ has codimension $(N-a)(e-a)$ by the rank of the coefficient matrix. The relative free locus over $B$ is smooth of relative dimension $n+e$. To exclude a smaller span on the general member, it suffices to show that its codimension exceeds the total loss of conditions on the equations, measured from $ed_i+1$ in row $i$.

For a plane image, restriction in degree $d$ has rank $\binom{d+2}{2}-\binom{d-e+2}{2}$, where $\binom j2=0$ for $j<2$. Subtracting the total loss from the codimension gives
$$
(N-2)(e-2)-\sum_i\left(ed_i+1-\binom{d_i+2}{2}+\binom{d_i-e+2}{2}\right)
=\begin{cases}
n-2 & e=3,\\
2n-c-4 & e=4.
\end{cases}
$$
This is positive unless $e=4$ and $c=n=4$. Then a plane quartic would force four quadrics in $\PP^8$ to contain the plane. This imposes $24$ conditions while the planes vary in dimension $18$.

For a quartic spanning $\PP^3$, a general plane section consists of four points in linear general position by uniform position \cite[Ch.~III, \S1]{ACGH85}. Its Hilbert function is $3$ in degree one and $4$ thereafter. The first difference of the Hilbert function of the curve is at least the Hilbert function of the section, by reduction modulo the general linear form and saturation. The rank in degree $d\geq1$ is therefore at least $4d$. The remaining codimension is at least $N-3-c=n-3>0$.

The loci $A_3(X)$ and $A_4(X)$ thus meet every dominant component with birational general member in the corresponding degree. Proposition~\ref{prop:pairs} gives the assertion.
\end{proof}

\subsection{The degree-six relation}

\begin{proposition}\label{prop:relation}
For distinct $a,b\in\Lambda$ one has
$$
a+b=p_4,\qquad 2p_3=p_4+a.
$$
\end{proposition}
\begin{proof}
The first equality follows from the smoothing of two distinct conics in Proposition~\ref{prop:34}. To prove the second, we use one tree with two partial smoothings.

Let $D^*\subset D^\circ$ be the locus of points admitting a free rational normal cubic transverse to $D^\circ$ there. It is open by smoothness of universal evaluation on $A_3(X)$. Every component of $D_1$ is ample, so Lemma~\ref{lem:free} shows that $D^*$ meets every component. Thus $D_1\setminus D^*$ has codimension at least two in $X$.

Take the conic $F$ of label $a$ through $x$. The finitely many conics through a general $x$ meet $D_1$ transversely and only in $D^*$, again by Lemma~\ref{lem:free}. Fix $y\in F\cap D^*$, a line $L$ through $y$, and a free rational normal cubic $G$ transverse to $D^\circ$ at $y$. Join $F,L,G$ to a contracted component $R$ over $y$ and put the mark on $F$ over $x$. Denote the tree by $\tau$.

The subtree $F\cup R\cup G$ is free. A tangent vector field on $F$ vanishing at the mark and nonzero at the point over $y$ extends to $R$ by its value there and then to $G$ by freeness. Its value on $R$ is transverse to $D^\circ$. Together with the image of the sections on $L$ it spans $T_yX$. Hence $\tau$ is unobstructed over $x$ by Lemma~\ref{lem:tree}(2).

Keep the edge $F\!-\!R$ and smooth the other two. The first branch remains a conic of label $a$. After forgetting this branch and stabilizing, the degree-four branch specializes to $L\cup G$. This branch is free by the transverse attachment argument, applied with an auxiliary smooth mark on $G$. Its general image is birationally parametrized since the limiting cycle is not divisible by two. By Lemma~\ref{lem:slide} the label of $\tau$ is $a+p_4$.

Instead keep the edge $G\!-\!R$ and smooth the other two. The branch carrying the mark smooths $F\cup L$ and is free by transversality. The other branch remains free. Both are cubics, so Lemma~\ref{lem:slide} gives $2p_3$ for the same label.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
For index at least three the assertion follows from Theorems~\ref{thm:high} and~\ref{thm:manin}. In index two, Proposition~\ref{prop:two} gives two monodromy orbits in each degree $e\geq2$. Only $p_e$ is fixed. In degree one the single orbit has more than one element. All lines through a general point are algebraically equivalent. Every free curve is algebraically equivalent to a sum of such lines by Theorem~\ref{thm:break} and Proposition~\ref{prop:sum}. Apply Lemma~\ref{lem:cycles}.

Suppose $I=1$. We claim that $\cL_x$ is generated by $\Lambda$ and $p_3$. All degree-four labels are sums of two conic labels. Assume by induction that every label of degree $4,\ldots,e-1$ is decomposable, with $e\geq5$. By Theorem~\ref{thm:break} a degree-$e$ label is a sum with a conic label or contains a degeneration obtained by attaching a line to a general map of degree $e-1$. In the latter case Lemma~\ref{lem:transport} gives a decomposition as well. This proves the claim.

Write a positive label as $k p_3+\sum_{i=1}^j a_i$ with $a_i\in\Lambda$. By Proposition~\ref{prop:relation} we may reduce to $k=0$ or $1$, replacing every pair of cubics by three conics of which two are distinct. For $k=1$ the result is independent of all $a_i$ by Proposition~\ref{prop:absorb}. For $k=0$ and at least two distinct summands, add two distinct ones first. The result is $p_4$, and further additions are independent of the choices. This gives one invariant label $p_e$ in each degree $e\geq3$. In even degree $2j$ the other labels are $ja$, $a\in\Lambda$. By Lemma~\ref{lem:cover} they are distinct and form a single nontrivial orbit. In degree two this orbit is the entire fiber. Theorem~\ref{thm:manin} now gives the classification.

Let $\alpha,\beta$ be the algebraic classes of the free conics and cubics. Then $2\beta=3\alpha$ by Proposition~\ref{prop:relation}. Thus $\gamma=\beta-\alpha$ satisfies $2\gamma=\alpha$ and $3\gamma=\beta$. Lemma~\ref{lem:cycles} gives $A_1(X)=\ZZ\gamma$ since $H\cdot\gamma=1$.

Finally, suppose a general member of some $P_e$ is a multiple cover. By Lemma~\ref{lem:multiple} the underlying map has anticanonical degree two. It must be a line in index two or a free conic in index one. In either case Lemma~\ref{lem:cover} places the map in the other dominant component, a contradiction. Thus the general member of $P_e$ is birational onto its image.

All conditions on the defining tuple in this argument concern finitely many degrees, at most four. For a fixed such tuple the open in $X$ used to define labels may depend on the degree. Thus one dense open of the parameter space suffices for the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:vf}]
If $f$ is very free, all summands of $f^*T_X$ have positive degree, and one has degree at least two by the nonzero differential $T_{\PP^1}\to f^*T_X$. Hence $Ie\geq n+1$. Conversely, existence in this range follows from \cite[Theorem~5.6]{CR}. To work over a single open of the parameter space, use that theorem in the first admissible degree if $I\geq2$, and in degrees $n+1,n+2$ if $I=1$. Attach a free line in the first case or a free conic in the second. The normalization sequence twisted by two smooth points on the very free branch has vanishing first cohomology, so the smoothing is very free. Iterating gives all required degrees.

The covers of Lemma~\ref{lem:cover} have trivial tangent summands, so all very free curves lie in the irreducible open free locus of $P_e$. Their locus is open there. Finally, Proposition~\ref{prop:pairs} and Koll\'ar's criterion \cite[Corollary~8]{Kol15} give the Lefschetz property for the indicated families. Explicitly, for any dense open $U\subset X$ and a general member $f$ the map $\pi_1(f^{-1}(U))\to\pi_1(U)$ is surjective.
\end{proof}

\section{Special complete intersections}\label{extra:section}

\subsection{The index-two bound}

Let $X$ be a smooth weighted complete intersection as above, with $I=2$ and $\rho(X)=1$. These hypotheses on the embedding and Picard number hold for a smooth well-formed weighted complete intersection of index two and dimension at least three by \cite[Proposition~2.11 and Corollary~2.14]{PS20} and \cite[Theorem~2.15]{PS21}.

Write $\Lambda$ for the set of the $\nu$ degree-one labels at a general point $x$. By Theorem~\ref{thm:break}, every label of degree $e$ can be written as a sum of $e$ elements of $\Lambda$. We first show that in testing invariance one can discard repeated summands.

\begin{lemma}\label{extra:support}
Let $S\subset\Lambda$ be nonempty and let $m_a\geq 1$ for $a\in S$. Then
$$
p=\sum_{a\in S}m_a a
\quad\text{is invariant if and only if}\quad
p_S=\sum_{a\in S}a
\quad\text{is invariant}.
$$
\end{lemma}

\begin{proof}
If $p_S$ is invariant, apply Proposition~\ref{prop:absorb} successively. Conversely, assume that $p$ is invariant and that $p_S$ is not. Let $h:Y\to X$ be the finite normalization of degree greater than one associated to the evaluation of the component of $p_S$ by Lemma~\ref{lem:evalcover}. Its general member lifts to $Y$.

We can take $x$ general with respect to all the evaluation covers of degrees of curves up to $\sum m_a$. Only finitely many such covers occur. Every line through $x$ avoids the images of the singular loci of their sources and meets their reduced branch divisors transversely at general smooth points. Indeed, this holds for a general free line in each covering family by smooth evaluation, and the incidence of lines is generically finite over $X$. We can also avoid the images of the intersections and singular loci of the prime divisors over the branch divisors.

Represent $p_S$ by a pointed bouquet of the corresponding lines, or by a single pointed line if $|S|=1$. It lifts to $Y$ by properness of the space of stable maps of fixed $h^*H$-degree. In fact, composition with a finite map preserves stability, and the image of this proper space contains the general pointed curve of the component. The lift lies in the \'etale locus of $h$. At a ramification point over a general point of a branch divisor, its local equation pulls back to a unit times a power of order at least two, contrary to transversality.

All the lifted lines have their indicated point at the same $y\in h^{-1}(x)$. Take $m_a$ copies of each lifted line and attach them to a pointed contracted component over $y$, using distinct flags. The case $\sum m_a=1$ is immediate. This bouquet maps to a bouquet of label $p$. Since $h$ is \'etale along the lift, the induced morphism of stable-map stacks is \'etale there. Indeed, any infinitesimal deformation of the composite lifts uniquely on the same deformed curve by formal \'etaleness. The bouquet is a smooth point of the stack and evaluation is smooth there by Lemma~\ref{lem:tree}. Varying the marked value, we obtain lifts of a dense open of the component of $p$. This contradicts Theorem~\ref{thm:manin}.
\end{proof}

Put $a\sim b$ in $\Lambda$ if $p+a=p+b$ for every invariant label $p$ of positive degree. As usual, each comparison involves only finitely many degrees. Equivalently, one may take the labels at a geometric generic point. By Proposition~\ref{prop:absorb}, each equivalence class is a union of monodromy orbits.

\begin{proposition}\label{extra:bounds}
Let $g$ be the number of equivalence classes of $\sim$, and let $m_e$ be the number of Manin components of degree $e$. Then
$$
1\leq m_e\leq \binom{e+g-1}{g-1}\qquad(e\geq\nu).
$$
If $m_q=1$ for some $q>\nu$, then $m_e=1$ for all $e\geq q$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:manin}, $m_e$ counts the invariant labels. For each class $C$ the sum $\sigma_C=\sum_{a\in C}a$ is invariant. Adding arbitrary lines to it gives invariant labels in all degrees at least $|C|$.

Write an invariant label of degree $e\geq\nu$ as a sum of lines and let $e_C$ count the terms belonging to $C$. Choose the first class $C$ in a fixed ordering with $e_C\geq |C|$. Retain one occurrence of each distinct summand in the expression. Their sum is invariant by Lemma~\ref{extra:support}. We may therefore replace each remaining summand by any element of its own class, since invariance persists after each addition. We can arrange that all elements of $C$ occur. Starting now with $\sigma_C$, we can replace all remaining terms by fixed representatives of their classes. Thus the vector $(e_C)_C$ determines the invariant label. Counting these vectors proves the bound.

Suppose $m_q=1$ and $q>\nu$. Every invariant sum of $q+1$ lines has a repetition. Removing one repeated term leaves an invariant sum by Lemma~\ref{extra:support}. Write $p_q$ for the unique invariant label of degree $q$ and choose an invariant label $p_{q-1}$ of degree $q-1$. For any $a,b\in\Lambda$ we have
$$
p_q+a=(p_{q-1}+b)+a=(p_{q-1}+a)+b=p_q+b.
$$
This proves $m_{q+1}=1$, and induction gives the assertion.
\end{proof}

\subsection{Changing the family of a line}

From now on let $X\subset\PP(V)=\PP^{n+c}$ be an ordinary smooth complete intersection of index two and dimension $n\geq3$. Denote by $F$ its scheme of lines.

We use the following observation at intersections of components of $F$. The line in their intersection may be obstructed.

\begin{lemma}\label{extra:change}
Suppose every irreducible component of $F$ is generically free. If two components share an irreducible locus of lines sweeping out a divisor $D\subset X$, their labels belong to the same equivalence class.
\end{lemma}

\begin{proof}
Let $p$ be an invariant label of degree $a-1>0$ and $B$ its component. Choose a dense open $U\subset X$ missed by every nonfree map of degree $a$. Evaluation on the pointed free members of $B$ meeting $U$ is smooth, with open image whose complement contains no divisor. Indeed a general member of $B$ meets $U$ and has positive intersection with every nonzero effective divisor since $\rho(X)=1$. Thus for a general flag $y\in L$ in the common family there is a free member $b$ of $B$ through $y$ meeting $U$.

Consider the unmarked stable-map stack near $b\cup_y L$. We may restrict to maps meeting $U$ with at most one node. The smooth-source locus is free of dimension $m=n+2a-3$. On the one-node locus we order the branches \'etale locally and shrink so that their degrees are $a-1$ and one, and the first branch stays free. This locus is smooth over the pointed line scheme by smooth evaluation on the first branch. It has pure dimension $m-1$ with free pairs dense on each component.

In the smooth stack of stable maps to $\PP(V)$, the equations of $X$ give $\sum_i(ad_i+1)$ local equations. Indeed, on every source tree the pullbacks of $\OO(d_i)$ have vanishing first cohomology. Thus the local dimension is at least $m$ and the two strata give equality. The local rings in a smooth chart are complete intersections, regular in codimension one by freeness on the smooth-source locus and at the generic points of the one-node locus. They are normal by Serre's criterion.

Consequently $b\cup_y L$ belongs to a unique component. Deform the flagged line into either family and match the other branch by smooth evaluation. Within each family the locus of such free pairs is irreducible, since evaluation on $B$ has geometrically irreducible general fiber and both evaluations are smooth. Its smoothing component is the one obtained by adding to $p$ a label of that family, as is seen by placing the junction at $x$. Both sums are invariant by Proposition~\ref{prop:absorb}. The equality of their unmarked components therefore gives equality of the labels.
\end{proof}

\subsection{The scheme of lines in dimensions four and five}

Remove all linear equations. Put $a_i=d_i-1$ and $A=\sum_i a_i=n-1$. We use the tangent spaces to the locus swept out by lines as in \cite[\S2]{Yu26}. We will need an estimate both for components of $F$ and for their pairwise intersections.

\begin{lemma}\label{extra:tangent}
Let $Z\subset F$ be an integral closed subvariety of dimension $m$, and let $Y$ be its sweep, of dimension $y=n-r$. On a general line $\ell=\PP(P)$ of $Z$ let $W\subset V\otimes\OO_\ell$ be the extension of the affine tangent spaces to the cone over $Y$ along $Y_{\mathrm{sm}}$. Set
$$
Q=(V\otimes\OO_\ell)/W,\qquad
b=\deg Q,\qquad M=(W/(P\otimes\OO_\ell))(1).
$$
Then $0\leq b\leq 2y-2-m$. There are exact sequences
\begin{equation}\label{extra:sequences}
0\longrightarrow K\longrightarrow Q\longrightarrow
\bigoplus_i\OO_\ell(a_i)\longrightarrow0,\qquad
0\longrightarrow M\longrightarrow N_{\ell/X}
\longrightarrow K(1)\longrightarrow0
\end{equation}
with $\operatorname{rk} K=r$, and $M$ is a direct sum of copies of $\OO_\ell$ and $\OO_\ell(1)$.
\end{lemma}

\begin{proof}
The Gauss map on $\ell$ extends by properness of the Grassmannian. The resulting subbundle $W$ has rank $y+1$ and contains $P\otimes\OO_\ell$. The gradients of the defining equations annihilate $W$ and are independent at every point of $\ell$. This gives the first sequence and, by the normal sequence of the line, the second.

The tangent space $T_\ell Z$ lies in $H^0(\ell,M)$, since the corresponding infinitesimal motions take values in $M$ at a general point of $\ell$. They generate $M$ generically by generic smoothness of the incidence over $Y$. Thus every summand of $M$ has degree at least zero and, by its inclusion in $N_{\ell/\PP(V)}$, at most one. In particular
$$
m\leq h^0(\ell,M)=2y-2-b.
$$
The global generation of $Q$ gives $b\geq0$.
\end{proof}

\begin{lemma}\label{extra:surface}
Suppose $n=4$ or $5$ and $m+1>y$. Let $p$ be general in $Y$ and take a complete integral curve of lines in $Z$ through $p$ meeting the general locus of flags. On the ruled surface over its normalization suppose given a rational family of subspaces $W'\subset V$ of codimension $c+1$ annihilated by the gradients at the corresponding points of $X$. Suppose the family is regular and constant along the section over $p$. If $b'$ is the degree of the quotient by $W'$ along a general ruling, then $b'\geq n-2$.
\end{lemma}

\begin{proof}
Write $\xi$ for the pullback of the hyperplane class. Its square is positive since the distinct lines through $p$ sweep a surface. Let $\mu$ be a birational morphism from a smooth surface to the ruled surface resolving the Grassmannian map, isomorphic near the section. Write $Q'$ for the resulting quotient bundle and still denote the pulled back divisor by $\xi$. The gradients give a surjection
$$
Q'\longrightarrow\bigoplus_i\OO(a_i\xi)
$$
with line bundle kernel. The divisor $\mu_*c_1(Q')$ on the ruled surface is numerically $b'\xi$, since both have degree $b'$ on a fiber and degree zero on the section. Consequently
$$
0\leq\int c_2(Q')
=\left(\sum_{i<j}a_i a_j + A(b'-A)\right)\xi^2.
$$
Here the inequality follows from global generation. Since $\sum_{i<j}a_i a_j\leq A(A-1)/2<2A$ for $A=3,4$, the claimed bound follows.
\end{proof}

\begin{proposition}\label{extra:cross}
For $n=4$ or $5$ every irreducible component of $F$ is generically free of dimension $n-1$. Every $(n-2)$-dimensional irreducible locus in the intersection of two distinct components sweeps out a divisor on $X$.
\end{proposition}

\begin{proof}
The scheme $F$ is cut out locally by $\sum_i(d_i+1)$ equations on $\Gr(2,V)$. Hence each component has dimension $m\geq n-1$. If it sweeps a divisor, Lemma~\ref{extra:tangent} gives $b\leq n-3$, contrary to Lemma~\ref{extra:surface} with $W'=W$. Here the Gauss map of $Y$ is regular near $p$, hence regular and constant along the section.

If $r\geq2$, the inequality $m\leq 2y-2$ leaves only $n=5$, $y=3$, $m=4$. Then the line joining two general points of $Y$ is contained in $Y$, since the space of ordered distinct points on one of the lines has dimension $m+2=2y$ and maps injectively to $Y\times Y$. Thus $Y$ is a linear $\PP^3$. This is impossible since on such a space there would be a surjection
$$
\OO_{\PP^3}^{c+2}\longrightarrow \bigoplus_i\OO_{\PP^3}(a_i)
$$
given by the gradients. Its rank-two kernel would have nonzero third Chern class, by expanding $\prod_i(1+a_iH)^{-1}$. It follows that every component covers $X$, hence is generically free of dimension $n-1$.

Now let $Z$ be a locus in the second assertion. At a general $\ell\in Z$ one has $H^1(\ell,N_{\ell/X})\ne0$, since otherwise $F$ would be smooth there. Its sweep $Y$ is therefore proper. Suppose $r\geq2$. Lemma~\ref{extra:tangent} with $m=n-2$ gives $r=2$ and $b\leq n-4$. Write
$$
K=\OO_\ell(s)\oplus\OO_\ell(b-A-s),\qquad s\geq b-A-s.
$$
By \eqref{extra:sequences}, $H^1(K(1))\ne0$, so $b-A-s\leq-3$. Thus
$$
b-s\leq n-4,\qquad b-A-2s\leq-2.
$$
Indeed $s\geq0$ if $b=n-4$, and $s\geq-1$ in the remaining case $(n,b)=(5,0)$. The maximal summand $R=\OO_\ell(s)\subset K$ is unique. Its inverse image $W'$ under $V\otimes\OO_\ell\to Q$ has codimension $c+1$ and quotient of degree $b'=b-s$.

We check that $W'$ satisfies the hypotheses of Lemma~\ref{extra:surface}. Work on the universal line over the normalization of $Z$. The subspace $W$ is defined on the whole of a general line, since a rational map from a normal variety to a Grassmannian is regular off a subset of codimension at least two. The subbundle $R$ there varies algebraically, by relative evaluation of $K(-s)$ after shrinking the base. We thus have a rational flag map recording $W\subset W'$. Its indeterminacy has dimension at most $n-3$, and so misses the entire fiber over a general point $p$ of the $(n-2)$-fold $Y$.

It remains to show constancy along a curve of lines through $p$. Suppose first that $b=n-4$. Equality holds in the tangent space estimate, hence $T_\ell Z=H^0(\ell,M)$ and $M$ has exactly one summand of degree one. As $q$ varies on $\ell$, the kernel of evaluation
$$
T_\ell Z\otimes\OO_\ell\longrightarrow M
$$
is therefore $\OO_\ell(-1)$. These are the infinitesimal variations of $\ell$ fixing $q$. At general $q$ both $W_q$ and the gradients are fixed under these variations. The differential of the flag map consequently induces a homomorphism
\begin{equation}\label{extra:differential}
\OO_\ell(-1)\longrightarrow \mathcal{H}om(R,K/R)
=\OO_\ell(b-A-2s).
\end{equation}
Indeed the differential of the incidence projection to $\PP(V)$ identifies its kernel along $\ell$ with the above kernel of normal evaluation. The factorization of the flag differential into the indicated subbundle extends from general $q$ to all of $\ell$. The homomorphism vanishes by the degree inequality.

If $n=5$ and $b=0$, the Gauss map of $Y$ is constant along a general line of $Z$, since $Q$ is globally generated of degree zero. A general fiber of the Gauss map has dimension at least two, as a one-dimensional family of lines passes through a general point of $Y$. It cannot have dimension three, since $Y$ would then be a linear $\PP^3$. Its closure is a plane. In fact, for a general $W$ in the image and a nonzero tangent vector $u:W\to V/W$ to this image, the vectors representing general points of the fiber belong to $\ker u$. This follows by lifting $u$ at a smooth point of the Gauss map and differentiating the inclusion of the point in its tangent space. Since $\dim W=4$, this puts the fiber in a plane. The lines of $Z$ through a general point of this plane fill its pencil, so all lines in the plane belong to $Z$. Along a general such line $\ell$, the variations in the pencil through $q$ form $\OO_\ell(-1)$, the kernel of evaluation for $N_{\ell/\PP^2}=\OO_\ell(1)$. They give \eqref{extra:differential} again.

In either case the fiber over a general $p\in Y$ has dimension one and the flag map has zero differential along its general points. In characteristic zero it is constant on a component of this fiber meeting the general locus. Lemma~\ref{extra:surface} applied to the enlarged subspace $W'$ contradicts $b'\leq n-3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:special} in index two]
Let $n\geq4$. By \cite[Th\'eor\`eme~2.1]{DM98} the scheme of lines is connected. Hence all lines are algebraically equivalent. They generate $A_1(X)$ by Theorem~\ref{thm:break} and Lemma~\ref{lem:cycles}, so degree induces the required isomorphism. The Lefschetz theorem gives $\rho(X)=1$. Proposition~\ref{extra:bounds} gives existence for $e\geq\nu$.

Suppose now that $n=4$ or $5$.
The scheme $F$ is a local complete intersection by Proposition~\ref{extra:cross} and the equation count. Thus it is connected in codimension one by \cite[Proposition~2.1]{Har62}. Indeed at the generic point of a maximal intersection of two unions of components of codimension at least two, the punctured local spectrum would be disconnected. Proposition~\ref{extra:cross} and Lemma~\ref{extra:change} now give $g=1$. The upper bound in Proposition~\ref{extra:bounds} is therefore one.
\end{proof}

\begin{example}
For a smooth index-two complete intersection of dimension four or five, the sufficient bounds in Theorem~\ref{thm:special} are as follows. The multidegrees are written after eliminating linear equations.
$$
\begin{array}{c|ccc|ccccc}
n&\multicolumn{3}{c|}{4}&\multicolumn{5}{c}{5}\\
(d_i)&(4)&(2,3)&(2,2,2)&(5)&(2,4)&(3,3)&(2,2,3)&(2,2,2,2)\\ \hline
\nu&24&12&8&120&48&36&24&16
\end{array}
$$
For example, for a smooth quintic fivefold the bound is $120$. On a general quintic fivefold Theorem~\ref{thm:classification} gives uniqueness starting in degree two.
\end{example}

\subsection{Algebraic equivalence on special members}

\begin{lemma}\label{lem:specialize}
Let $\cX\to S$ be a smooth projective family with relatively ample polarization over a smooth integral complex variety. Suppose the locus of free maps of degree $e>0$ on the geometric generic fiber is nonempty and irreducible. On each fiber any two free maps of degree $e$ have algebraically equivalent image cycles, counted with multiplicities.
\end{lemma}
\begin{proof}
In the proper relative space of unmarked stable maps of degree $e$, take the reduced closure $T$ of the image of the generic free locus. It is integral and its geometric generic fiber is integral. Its finite Stein factor is birational over the normal base $S$, hence is $S$. In particular every fiber of $T\to S$ is connected. A free map on a special fiber deforms with the target by the vanishing of $H^1(\PP^1,f^*T_{X_s})$. More precisely the relative morphism scheme is smooth over $S$ at $f$, so $f$ is in the closure of the generic free locus. Its stable map therefore belongs to $T$. The morphism sending a stable map to its pushforward cycle takes each connected fiber into a connected subset of the Chow variety. This gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:special} in index one]
A line exists on every smooth member. Indeed the two expected-dimension inequalities of \cite[Th\'eor\`eme~2.1]{DM98} hold for a general member, and the incidence of lines is proper over the parameter space. Since the degree map is surjective, Lemma~\ref{lem:cycles} implies the existence of a free curve of odd degree on $X$.

Consider the family over the open set of smooth defining tuples. For each odd $e\geq3$ the generic free locus is irreducible by Theorem~\ref{thm:classification}. By Lemma~\ref{lem:specialize}, on the given $X$ any two free curves of the same odd degree are algebraically equivalent. Write any degree-zero class as the difference of two sums of free classes of equal degree. If the common degree is even, add the same odd free class on both sides. Represent each sum by a free map, by choosing curves through a common general point and smoothing their bouquet. The common degree is odd, so the two sums are equal in $A_1(X)$. This proves injectivity. The eventual existence assertion follows from Corollary~\ref{cor:orbit}.
\end{proof}

\end{document}